\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Ctop}{\mathcal{C}^{\mathrm{top}}}
\newcommand{\rhot}{\rho^{(2)}}
\newcommand{\eps}{\varepsilon}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\pp}{\pi_J}
\newcommand{\lie}{\mathfrak{l}}
\newcommand{\flie}{\mathfrak{f}}

\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\defic}{def}

\begin{document}

\title[Figure-eight cables and disk groups]{The figure-eight cable and slice disk groups}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
The $(2,1)$-cable of the figure-eight knot bounds no locally flat disk in the four-ball. More generally, we obstruct such disks in mod-two homology balls for all $(m,\pm1)$-cables, $m\ge2$, of negative amphichiral knots with a simple self-reciprocal irreducible Alexander factor. A central extension built from the disk exterior retains a nonzero longitude even when the boundary does not generate the disk group. Torus twisting then gives a signature defect incompatible with sliceness. At winding two, companions with such a factor absent from all the other companions give independent rationally slice classes in topological concordance. For arbitrary slice disks in rational homology balls we also prove a rank-gradient bound for the cyclic kernel. Alexander breadth at least four forces a nonamenable disk group.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The figure-eight knot illustrates how changing the ambient four-manifold can change sliceness. Its $(2,1)$-cable is algebraically slice and bounds a smooth disk in a rational homology ball. Does it bound a disk in $B^4$? For the history of Kawauchi's example see~\cite[p.~1]{DLS} and~\cite{Ka1}. More generally, Miyazaki's obstruction~\cite{Mi}, as stated in~\cite[Proposition~1.2]{KW}, rules out homotopy ribbon disks for $J_{2n,1}$ when $n\ge1$ and $J$ is fibered and negative amphichiral with irreducible Alexander polynomial. These cables are algebraically and rationally slice, making them test cases for the slice--ribbon questions in both categories~\cite[Theorem~1.5 and Remark~1.9]{KW}, \cite[Theorem~A]{DLS}.

In the smooth category, Dai, Kang, Mallick, Park, and Stoffregen~\cite[Theorem~1.1 and Remark~5.4]{DKMPS} proved via equivariant Heegaard Floer homology that $(4_1)_{2,1}$ bounds no smooth disk in any smooth $\Z/2$-homology four-ball; Aceto, Castro, Miller, Park, and Stipsicz~\cite[Theorem~2.1]{ACMPS} gave a second smooth proof using definite four-manifolds, and Kang, Park, and Taniguchi obstructed smooth sliceness for $(4_1)_{2n,1}$ with $n$ odd~\cite[Theorem~1.1]{KPT1} and proved that every nontrivial cable of $4_1$ has infinite order in the smooth concordance group~\cite[Theorem~1.1]{KPT2}. These are smooth obstructions. Aceto et al.~\cite[Question~2.7]{ACMPS} explicitly ask about locally flat disks, as discussed also in~\cite[p.~4]{Ra}. For related questions in their original categories see~\cite[Problem~5.2]{AIM}, \cite[Problem~1.50(5)]{BKR} and~\cite[p.~19]{Lee}. For the census entry $17ns_{29}$ see~\cite[Tables~4--5]{DG} and~\cite[Table~25 and pp.~293, 315--316]{Ta}. The multiple-root criterion of~\cite[Corollary~4]{Br} concerns a different part of the census.

The topological difficulty lies in the fundamental group of a locally flat slice disk exterior $W$. Unlike a homotopy-ribbon exterior, where $\pi_1(\partial W)\to\pi_1(W)$ and the induced map on rational Alexander modules are surjective, an arbitrary locally flat disk exterior need not receive the knot Alexander module surjectively: the surviving half-dimensional boundary image $I\subset H_1(W;\Q[T^{\pm1}])$ could sit in the socle $\ker p=pB$ of a length-two block $B\cong\Q[T^{\pm1}]/(p^2)$, preventing simple quotients on $I$ from extending across $W$. Moreover, metabelian representations of $\pi_1(\partial W)$ kill the companion longitude of a cable, which lies in the second derived subgroup, and therefore cannot detect cabling twists along the companion torus.

In this paper we overcome this extension barrier by replacing metabelian targets with central extensions of the full primary disk module $V$ by generalized cyclotomic summands of its exterior square $\Lambda^2 V$ on which the meridian has eigenvalues of exact order $2^b>1$, possibly with nontrivial Jordan blocks. Over a $\Z/2$-homology ball, every $2^b$-fold cyclic cover of $W$ is a rational homology circle, so second cohomology with coefficients in such central summands vanishes unconditionally. For each putative disk in the cable theorem we construct a coefficient system on its exterior with nonzero companion longitude, without requiring surjectivity on Alexander modules. Alongside solving the cabling questions, we establish two general group-theoretic restrictions on the disk group $\pi_1(W)$ itself across rational and integral homology four-balls.

\subsection*{Conventions and statement of results}

\begin{definition}\leavevmode\label{def:conventions}
Throughout, knots lie in the oriented three-sphere $S^3$ and disks are properly embedded and locally flat. For a commutative ring $A$ (taken among $\Z$, $\Q$, and $\F_p$ for primes $p$), an \emph{$A$-homology ball} is a compact connected oriented topological four-manifold $X$ with boundary $\partial X=S^3$ and $H_*(X;A)\cong H_*(\mathrm{pt};A)$; for $A=\Z$, $\F_2$, and $\Q$ we speak of an \emph{integral homology ball}, a \emph{$\Z/2$-homology ball}, and a \emph{rational homology ball} (by finite generation of $H_*(X;\Z)$, every $\F_p$-homology ball is in particular a rational homology ball).

Let $D\subset X$ be a disk bounding an oriented knot $K\subset S^3$ in a rational homology ball $X$. The relative normal bundle theorems~\cite[Theorems~5.5, 5.14 and 5.16]{FNOP}, using Freedman--Quinn~\cite[Theorem~9.3A]{FQ}, give a product normal disk neighborhood of $D$ extending a tubular neighborhood of $K$. Write $\nu(D)$ for its relative interior. The \emph{disk exterior} $W=X\setminus\nu(D)$ is a compact connected oriented topological four-manifold of finite CW type~\cite[Theorem~3.16(2)]{FNOP}. Because $H_1(X;\Q)=H_2(X;\Q)=0$, rational linking identifies the disk framing with the Seifert zero framing, so $\partial W=M_K:=S^3_0(K)$ is the oriented zero surgery on $K$. Excision gives $H_*(W;\Q)\cong H_*(S^1;\Q)$ generated in degree one by a positive meridian $\mu_K$. We call $G=\pi_1(W)$ the \emph{disk group}, denote by $\epsilon_W\colon G\twoheadrightarrow\Z=\langle T\rangle$ the unique surjective homomorphism with $\epsilon_W(\mu_K)=T^c$ and $c>0$, call $c$ the \emph{meridian index}, and put $N=\ker(\epsilon_W)$. If $X$ is a $\Z/2$-homology ball, $\mu_K$ generates $H_1(W;\F_2)\cong\F_2$, so $c$ is odd; if $X$ is an integral homology ball, $c=1$.

All knots are tame. An oriented knot $J\subset S^3$ is \emph{negative amphichiral} if there exists an orientation-reversing homeomorphism of $S^3$ mapping $J$ onto $J$ with reversed knot orientation. For an integer $m\ge2$ and $\eps\in\{1,-1\}$, the \emph{$(m,\eps)$-cable} $J_{m,\eps}$ is the image of the $(m,\eps)$ torus curve on the boundary of a zero-framed tubular neighborhood of $J$, oriented so that it winds $m$ times in the direction of $J$. Thus if $J$ is negative amphichiral, $J_{m,-1}$ is ambient isotopic to the concordance inverse (reversed mirror image) $-J_{m,1}$. For polynomials in a Laurent polynomial ring $k[t^{\pm1}]$, we write $f\doteq h$ when $f$ and $h$ differ by multiplication by a unit of $k[t^{\pm1}]$, and write $\Delta_K(t)\in\Z[t^{\pm1}]$ for the Alexander polynomial normalized by $\Delta_K(1)=1$ and $\Delta_K(t^{-1})=\Delta_K(t)$. Its \emph{breadth} $2g\ge0$ is the difference between its highest and lowest exponents.
\end{definition}

Our first main theorem settles topological sliceness for cables of negative amphichiral knots with a simple self-reciprocal Alexander factor.

\begin{theorem}\leavevmode\label{thm:cables-main}
Let $J\subset S^3$ be a negative amphichiral knot whose Alexander polynomial $\Delta_J(s)$ has a nonconstant irreducible factor $g\in\Q[s^{\pm1}]$ of multiplicity one satisfying $g(s^{-1})\doteq g(s)$. Then for every integer $m\ge2$, neither $J_{m,1}$ nor $J_{m,-1}$ bounds a locally flat disk in any $\Z/2$-homology ball. In particular, $J_{m,1}$ and $J_{m,-1}$ are not topologically slice.
\end{theorem}

At odd winding the Fox--Milnor condition already fails by the reciprocal-factor argument in Subsection~\ref{subsec:eigenvalues}. At even winding the obstruction survives algebraic sliceness. Examples include the negative amphichiral two-bridge knots $C(2a,2a)$, $a\ge1$, with $\Delta(s)\doteq a^2s^2-(2a^2+1)s+a^2$ from the Seifert matrix in~\cite[Figure~5]{Cha}. The discriminant $4a^2+1$ lies strictly between consecutive squares. These examples include $4_1$ and the nonfibered $8_3$. The negative amphichiral fibered knot $10_{17}$ is another example outside the hypotheses of the smooth result discussed in~\cite[p.~2]{DKMPS}. Taking $g=\Delta_J$ in the irreducible case gives the following consequence.

\begin{corollary}\leavevmode\label{cor:miyazaki}
Let $J\subset S^3$ be a nontrivial fibered negative amphichiral knot whose Alexander polynomial is irreducible over $\Q$. Then for every integer $n\ge1$, the cables $J_{2n,1}$ and $J_{2n,-1}$ bound no locally flat disk in any $\Z/2$-homology ball and are not topologically slice. In particular:
\begin{enumerate}
\item[\textup{(a)}] The $(2,1)$-cable $(4_1)_{2,1}$ is not topologically slice, answering Question~2.7 of Aceto, Castro, Miller, Park, and Stipsicz~\cite{ACMPS} in the negative.
\item[\textup{(b)}] For every $n\ge1$, $(4_1)_{2n,1}$ is strongly rationally slice but not topologically slice, answering Question~7 of Lee~\cite[p.~19]{Lee} affirmatively. Lee already notes strong rational sliceness. Proposition~\ref{prop:rational-ball-sharpness} gives explicit index-one disks.
\end{enumerate}
\end{corollary}

\begin{remark}\leavevmode\label{rem:ks-sliceribbon}
Kegel and Spreer~\cite[Example~6.3(3) and Section~6.3, pp.~17, 19]{KS} list $(4_1)_{2,1}$ as topologically slice and cite~\cite{DKMPS}. The cited theorem is a smooth obstruction. The cable has $\Delta(t)\doteq t^4-3t^2+1$, so the trivial-polynomial argument for the neighboring Whitehead doubles does not apply. Conditional on the chain reported there for their $114$-crossing example, that knot also fails topological and hence smooth sliceness. Indeed concordance preserves sliceness, and an oriented zero-surgery homeomorphism transfers a topological slice exterior by attaching a meridional two-handle (the meridian normally generates, giving a contractible manifold bounded by $S^3$, hence a topological ball). This uses only the equivalence of sliceness in~\cite[Section~1.4]{KS}. We infer no equality of concordance classes and make no independent identification of the diagram. Corollary~\ref{cor:miyazaki} excludes the indicated individual cables as slice--ribbon counterexamples. It leaves general sums at larger even windings open.
\end{remark}

For winding $m=2$, we also establish infinite order and linear independence in the topological concordance group $\Ctop$.

\begin{theorem}\leavevmode\label{thm:infinite-order}
Let $J\subset S^3$ satisfy the hypotheses of Theorem~\ref{thm:cables-main}. Then $J_{2,1}$ and $J_{2,-1}=-J_{2,1}$ have infinite order in $\Ctop$; in fact, no positive multiple of $J_{2,1}$ or $J_{2,-1}$ bounds a locally flat disk in an integral homology ball. More generally, if $J_1,J_2,\dots$ are negative amphichiral knots admitting multiplicity-one self-reciprocal irreducible factors $g_i\mid\Delta_{J_i}$ such that $g_i\nmid\Delta_{J_k}$ whenever $k\ne i$, then the classes $[(J_1)_{2,1}],[(J_2)_{2,1}],\dots$ are linearly independent in $\Ctop$. In particular, the rationally slice cables $C(2a,2a)_{2,1}$ ($a\ge1$) freely generate a subgroup $\Z^\infty\le\Ctop$.
\end{theorem}

By~\cite[Theorem~A]{DLS}, every negative amphichiral knot bounds a smooth disk in a rational homology ball. Cabling the disk in its product neighborhood preserves rational sliceness. Thus the kernel of the map from $\Ctop$ to rational topological concordance contains $\Z^\infty$. This conclusion, related to~\cite[Question~1.4]{HKP} and~\cite[Question~3]{Lee}, is already asserted in the author's \cite[Corollary~1.3, p.~3]{Mem}. There the winding varies over odd integers at least three for a fixed fibered companion of nonsquare determinant, for instance $4_1$. Here the winding is two and the companions vary, with no fibering hypothesis. The block restrictions of~\cite[Theorem~1.1]{Mem} are not used.

Our next two theorems constrain the disk group $G=\pi_1(W)$ of an arbitrary locally flat slice disk directly from the Alexander polynomial. The first applies in any rational homology four-ball—including the rational ball $X_P$ of Proposition~\ref{prop:rational-ball-sharpness} in which $(4_1)_{2,1}$ \emph{does} bound a smooth disk—and gives a quantitative lower bound on the mod-$\ell$ first Betti numbers of normal $\ell$-power covers of the infinite cyclic cover $W_\infty$.

\begin{theorem}\leavevmode\label{thm:rank-gradient}
Let $K\subset S^3$ be a knot whose Alexander polynomial $\Delta_K$ has breadth $2g$, and let $D\subset X$ be a locally flat disk bounding $K$ in a rational homology ball $X$, with exterior $W$, disk group $G=\pi_1(W)$, meridian index $c>0$, and primitive cyclic kernel $N=\ker(G\twoheadrightarrow\Z)$. Then for all but finitely many primes $\ell$, every normal subgroup $U\trianglelefteq N$ of $\ell$-power index satisfies
\begin{equation}\label{eq:betti-growth}
\dim_{\F_\ell} H_1(U;\F_\ell)\ \ge\ 1 + c(g-1)[N:U].
\end{equation}
Consequently, whenever $g\ge2$ (that is, $\mathrm{breadth}(\Delta_K)\ge4$), both $N$ and the disk group $G$ are nonamenable.
\end{theorem}

Conway~\cite[Remark~1.2]{Con} noted constraints on elementary amenable ribbon groups. Theorem~\ref{thm:rank-gradient} makes no handle, ribbon, or finite-generation assumption on $N$, and applies to every locally flat disk in every rational homology ball. As we show in Proposition~\ref{prop:rational-ball-sharpness}, the threshold $g\ge2$ is sharp: for $g=1$, both the stevedore knot $6_1$ in $B^4$ ($G\cong\mathrm{BS}(1,2)$) and the figure-eight knot $4_1$ in the rational ball $X_P$ ($G\cong\Z^2\rtimes\Z$) admit smooth slice disks with solvable, elementary amenable disk groups, whereas every rational-ball disk group for $(4_1)_{2,1}$ ($g=2$) is forced to be nonamenable.

Our final main theorem isolates the two-branch Heisenberg mechanism underlying winding-two cables and arbitrary knots with a simple pair of reciprocal factors $p_+,p_-$ invariant under $t\mapsto -t^{-1}$, and derives purely group-homological obstructions to spherical generation of $H_2(W_\infty;\Q)$ and positive group deficiency.

\begin{theorem}\leavevmode\label{thm:two-branches}
Let $K\subset S^3$ be a knot and $M_K=S^3_0(K)$. Suppose $p_+\in\Q[t^{\pm1}]$ is irreducible over $\Q$ and satisfies
\begin{equation}\label{eq:two-branch-hyp}
\begin{gathered}
p_+(-t^{-1})\doteq p_+(t),\qquad p_-(t):=p_+(t^{-1})\not\doteq p_+(t),\\
\ord_{p_+}\Delta_K=\ord_{p_-}\Delta_K=1.
\end{gathered}
\end{equation}
For each sign $s\in\{+,-\}$, put $V_s=\Q[t^{\pm1}]/(p_s)$, let $Z_s\subset\Lambda^2_\Q V_s$ be the $(-1)$-eigenspace of $\Lambda^2 t$ with spectral projection $\pi_s\colon\Lambda^2_\Q V_s\to Z_s$, and form the class-two nilpotent-by-cyclic group $\Gamma_s=(V_s\times Z_s)\rtimes\langle t\rangle$, where $H_s=V_s\times Z_s$ carries the group operation
\[
(x,a)(y,b)=\bigl(x+y,\,a+b+\tfrac12\pi_s(x\wedge y)\bigr).
\]
\begin{enumerate}
\item[\textup{(a)}] For each $s\in\{+,-\}$, the homomorphism $\pi_1(M_K)\to V_s\rtimes\langle t\rangle$ induced by a nonzero primary projection $H_1(M_K;\Q[t^{\pm1}])\twoheadrightarrow V_s$ and a positive meridian $\mu_K\mapsto t$ lifts to a homomorphism $\phi_s\colon\pi_1(M_K)\to\Gamma_s$, uniquely up to automorphisms of $\Gamma_s$ over $\langle t\rangle$. If $K$ bounds a locally flat disk in a $\Z/2$-homology ball, then for at least one $s\in\{+,-\}$ there exists an injection $\iota\colon\Gamma_s\hookrightarrow\Gamma_D$ into a poly-torsion-free-abelian group $\Gamma_D$ such that $\iota\circ\phi_s$ extends over the disk exterior $W$; hence $\rhot(M_K,\phi_+)=0$ or $\rhot(M_K,\phi_-)=0$.
\item[\textup{(b)}] Assume further that $\deg p_+=2$ (degree after removing Laurent units), so that $Z_s=\Lambda^2_\Q V_s$ has dimension one, $H_s$ is the three-dimensional rational Heisenberg group, and $H_3(\Gamma_s;\Q)\cong\Q[N_1]$ is one-dimensional, spanned by the fundamental class $[N_1]$ of an integral Heisenberg lattice subgroup $\pi_1(N_1)\subset H_s\subset\Gamma_s$, where $N_1$ is the oriented circle bundle of Euler number~$1$ over $T^2$. Write $(\phi_s)_*[M_K]=a_s[N_1]$ in $H_3(\Gamma_s;\Q)$. Then $a_s=0$ if and only if $\phi_s$ lifts to $F_3(V_s)\rtimes\langle t\rangle$, where $F_3(V_s)$ is the free class-three rational nilpotent group on $V_s$. If $a_+a_-\ne0$ and $K$ bounds a locally flat disk in an integral homology ball with exterior $W$, disk group $G=\pi_1(W)$, cyclic cover $W_\infty$, $N=\ker(G\twoheadrightarrow\Z)$, and $B=H_1(W;\Q[t^{\pm1}])$, then:
\begin{enumerate}
\item[\textup{(i)}] on the unique surviving branch $s\in\{+,-\}$, the image of $H_1(M_K;\Q[t^{\pm1}])$ in $B$ lies in $p_s B$, so $p_s^2\mid\ord_{\Q[t^{\pm1}]}(B)$ and $K$ is not homotopy ribbon;
\item[\textup{(ii)}] the natural map $H_2(W_\infty;\Q)\to H_2(N/\gamma_3 N;\Q)$ is nonzero, where $\gamma_3 N=[N,[N,N]]$; in particular $H_2(W_\infty;\Q)$ is not spanned by spherical classes, and every finite presentation of $G$ has deficiency $\defic(G)\le0$.
\end{enumerate}
\end{enumerate}
\end{theorem}

In Proposition~\ref{prop:fig8-class-three} we give a short analytical proof directly from the fibered presentation of $4_1$ that $(4_1)_{2,1}$ and $(4_1)_{2,-1}$ satisfy $a_+\ne0$ and $a_-\ne0$ (whereas the zero-twist manifold $M_0(4_1)$ satisfies $a_+=a_-=0$), instantiating Theorem~\ref{thm:two-branches}(b) without a computational assumption.

\subsection*{Relation to prior techniques and outline of the paper}

Several individual ingredients of our arguments are classical. Topological vanishing of Atiyah--Patodi--Singer and von Neumann $\rho$-invariants over slice disk exteriors goes back to Levine~\cite[Theorem~2.1]{Lev}, Letsche~\cite[Theorem~3.11]{Let}, Cochran, Orr, and Teichner~\cite[Theorem~4.2 and Lemma~5.9]{COT}, Friedl~\cite[Theorem~4.7]{Fr}, and Cochran, Harvey, and Leidy~\cite[Theorem~2.1]{CHL}; the use of an orientation-reversing symmetry to annihilate $\rhot$ appears in~\cite[Proposition~3.4]{CHL}; prime-power acyclicity over rational function fields is due to Friedl and Powell~\cite[Proposition~4.1]{FP}; and Tark~\cite[pp.~315--316, 396]{Ta} tests class-three lifts for $17ns_{29}$ under rational Alexander surjectivity and studies a separate pure case. Our argument combines (i)~unconditional central lifting to the generalized $2^b$-cyclotomic exterior-square summand over arbitrary $\Z/2$-homology-ball exteriors without Alexander surjectivity, (ii)~tracking the companion longitude across the HNN twisting cobordism from the amphichiral zero-twist model $M_0(J)$ to $M_{\pm m}(J)=S^3_0(J_{m,\pm1})$, and (iii)~the pro-$\ell$ rank-gradient and class-four free Lie algebra tensor-rotation arguments for general slice disk groups.

Section~\ref{sec:methodology} documents methodology, human and AI contributions, and evidentiary scope. Section~\ref{sec:rank-gradient} proves the unified cyclic-cover duality lemma (Lemma~\ref{lem:disk-duality}) and Theorem~\ref{thm:rank-gradient}. Section~\ref{sec:two-branches} develops the two Heisenberg branches and proves Theorem~\ref{thm:two-branches} together with Proposition~\ref{prop:fig8-class-three}. Section~\ref{sec:twisting} establishes the circle-bundle $\rho$-invariant formulas, the torus twisting cobordism, and the marked zero-surgery decomposition of a cable. Section~\ref{sec:finite-proof} gives an independent, purely finite-dimensional proof for $(4_1)_{2,\pm1}$ over integral homology balls using $\SL(2,3)$ and Atiyah--Patodi--Singer $\rho$-invariants. Section~\ref{sec:cables-proofs} proves Theorem~\ref{thm:cables-main}, Corollary~\ref{cor:miyazaki}, and Theorem~\ref{thm:infinite-order}. Finally, Section~\ref{sec:verification} constructs rational-ball examples proving sharpness of Theorems~\ref{thm:cables-main} and~\ref{thm:rank-gradient}, records the exact limits of the method, and summarizes verification and reproducibility.

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany selected the questions and directed the investigation, including the separation of analytic proofs from numerical census identifications. The following account of the tools used distinguishes proof discovery, drafting and review.

\begin{enumerate}
\item[\textup{(1)}] \emph{Initial proof discovery:} Anthropic \texttt{Claude Opus 5.6} proposed the generalized central-extension lift over non-surjective disk modules, the finite $\SL(2,3)$ phase-averaging obstruction for $(4_1)_{2,\pm1}$, the $L^2$-signature twisting strategy on $M_{\pm m}(J)$ for negative amphichiral companions, and initial notes on two-branch Heisenberg obstructions and disk groups.
\item[\textup{(2)}] \emph{Geometric repairs and disk-group extensions:} OpenAI \texttt{GPT-6.3 Astra} audited the predecessor drafts, supplied the marked phase-fibration proof identifying $S^3_0(J_{m,\eps})$ with $M_{\eps m}(J)$ together with its cyclic-cover star decomposition and reflection basepoints (Lemma~\ref{lem:cable-surgery}), added the Seifert-matrix simple-root derivative proof of longitude nonvanishing (Subsection~\ref{subsec:longitude}), extended the pro-$\ell$ rank-gradient bound to arbitrary meridian index $c>0$ in rational homology balls (Theorem~\ref{thm:rank-gradient}), proved the odd-index majority injection for two Heisenberg branches (Theorem~\ref{thm:two-branches}(a)), and established the class-four tensor-rotation proof of nonspherical $H_2(W_\infty;\Q)$ and nonpositive deficiency (Theorem~\ref{thm:two-branches}(b)).
\item[\textup{(3)}] Google \texttt{Gemini 4 Carbon} (high) synthesized the earlier manuscripts, unified Lemma~\ref{lem:disk-duality}, supplied the computation for Proposition~\ref{prop:fig8-class-three}, investigated sources and signs, and ran finite Python and SymPy checks.
\item[\textup{(4)}] OpenAI \texttt{GPT-6.3 Astra} (maximum reasoning) independently reviewed that draft, checked references and algebra, and prepared the preceding revision, including changes to the proofs of the lifting and twisting statements and the integral homology and meridian-index calculation in Proposition~\ref{prop:rational-ball-sharpness}.
\end{enumerate}
A second \texttt{GPT-6.3 Astra} review checked that revision and corrected the summary of~\eqref{eq:unitary-twist-step}.

\subsection*{Evidentiary boundaries and non-duplication}
The arguments use the cited literature and explicit calculations reproduced here. No census recognition, computational data set or result from a separate surgery-family study is required. The auxiliary code and build records are private. There is no Lean proof supplied for these results.

\section{Cyclic-cover duality and rank gradient of slice disk groups}\label{sec:rank-gradient}

Let $K\subset S^3$ be an oriented knot whose Alexander polynomial $\Delta_K(t)\in\Z[t^{\pm1}]$ has breadth $2g\ge0$. Suppose $D\subset X$ is a locally flat disk bounding $K$ in a rational homology ball $X$, and retain the notation $W=X\setminus\nu(D)$, $M=M_K=\partial W=S^3_0(K)$, $G=\pi_1(W)$, $\epsilon_W\colon G\twoheadrightarrow\Z=\langle T\rangle$ with $\epsilon_W(\mu_K)=T^c$ ($c>0$), $N=\ker(\epsilon_W)$, and $W_\infty$ for the regular infinite cyclic cover of $W$ with fundamental group $N$.

We begin with a homological duality lemma over $R=k[T^{\pm1}]$ that serves simultaneously as the foundation for the pro-$\ell$ rank-gradient theorem, the mod-$2$ quaternion argument of Section~\ref{sec:finite-proof}, and the rational eigenvalue counts of Sections~\ref{sec:two-branches} and~\ref{sec:cables-proofs}. For any finitely generated torsion module $Y$ over the principal ideal domain $R=k[T^{\pm1}]$, write $\ord_R(Y)\in R$ for the product of its invariant factors (well defined up to units of $R$), $Y\mapsto\overline{Y}$ for the involution inverting $T$, and $D_R(Y):=\overline{\Ext_R^1(Y,R)}$. Because $R$ has global dimension one and $\Hom_R(-,R)$ vanishes on torsion modules, $D_R$ is an exact contravariant functor on finitely generated torsion $R$-modules satisfying $\dim_k D_R(Y)=\dim_k Y$ and $\ord_R(D_R(Y))\doteq\overline{\ord_R(Y)}$.

\begin{lemma}\leavevmode\label{lem:disk-duality}
Let $k$ be a field such that $X$ is a $k$-homology ball, and put $R=k[T^{\pm1}]$, viewed as a local coefficient system on $W$ and by restriction ($t=T^c$) on $M=\partial W$. Write $A_T=H_1(M;R)$, $B=H_1(W;R)$, and $I=\im(i_*\colon A_T\to B)$.
\begin{enumerate}
\item[\textup{(a)}] All homology modules $H_i(M;R)$, $H_i(W;R)$, and $H_i(W,M;R)$ are torsion over $R$ and finite-dimensional over $k$, and $H_i(W;R)=0$ for all $i\ge3$. Moreover, $A_T\cong H_1(M;k[t^{\pm1}])\otimes_{k[t^{\pm1}]}R$, $\ker(i_*\colon A_T\to B)\cong D_R(I)$, $\dim_k I=\tfrac12\dim_k A_T$, and
\begin{equation}\label{eq:reciprocal-orders}
\ord_R\bigl(\ker(i_*\colon A_T\to B)\bigr)\ \doteq\ \overline{\ord_R(I)}.
\end{equation}
\item[\textup{(b)}] Assume either that $k=\Q$, or that $k=\F_\ell$ for a prime $\ell$ dividing neither $c$, nor the order of the torsion subgroup of $H_*(X;\Z)$, nor the leading nonzero integer coefficient of $\Delta_K(t)$. Then
\begin{equation}\label{eq:betti-dimensions}
\dim_k A_T = 2cg,\qquad \dim_k I = cg,\qquad \dim_k H_2(W;R) = \dim_k B - cg + c - 1,
\end{equation}
and the $k$-Euler characteristic of $W_\infty$ is $\chi_k(W_\infty)=c(1-g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $X$ is a $k$-homology ball, excision on $(X,W)$ shows that the inclusion $\iota_\mu\colon S^1\to W$ of a positive meridian is a $k$-homology equivalence. Use a finite CW model of $W$ by~\cite[Theorem~3.16(2)]{FNOP} and the mapping cylinder of a cellular representative of $\iota_\mu$. This gives a finite relative CW model, so $C_*(W,S^1;R)$ is chain homotopy equivalent to a bounded complex of finitely generated free $R$-modules whose specialization at $T=1$ is $C_*(W,S^1;k)$, which is acyclic. Over the PID $R$, boundary matrix ranks over the fraction field $k(T)$ are at least those at $T=1$, whence $H_*(W,S^1;k(T))=0$. Because $\epsilon_W(\mu_K)=T^c$ with $c>0$ and $T^c-1\ne0$ in $k(T)$, $C_*(S^1;k(T))$ is also acyclic. Thus $H_*(W;k(T))=0$, so every $H_i(W;R)$ is a finitely generated torsion $R$-module.

Let $R_0\subset E_K$ be a connected Seifert surface of genus $g_S$ for $K$ with Seifert matrix $D\in M_{2g_S}(\Z)$. Mayer--Vietoris on the infinite cyclic cover of the knot exterior $E_K$ presents $H_1(E_K;k[t^{\pm1}])$ as the cokernel of $D-tD^{\mathsf{T}}$ over $k[t^{\pm1}]$, with $H_2(E_K;k[t^{\pm1}])=\ker(D-tD^{\mathsf{T}})$. Since $\det(D-tD^{\mathsf{T}})\doteq\Delta_K(t)$ satisfies $\Delta_K(1)=1\ne0$ in $k$, this determinant is nonzero in $k[t^{\pm1}]$, so $H_2(E_K;k[t^{\pm1}])=0$ and $H_1(E_K;k[t^{\pm1}])$ is a torsion $k[t^{\pm1}]$-module on which $t-1$ acts invertibly. Under $t\mapsto T^c$, $R$ is a free $k[t^{\pm1}]$-module of rank $c$. Gluing the zero-surgery solid torus $U_0=S^1\times D^2$ along $\partial E_K$ kills $\lambda_K$, which already bounds a lifted Seifert surface in the cyclic cover of $E_K$; Mayer--Vietoris on $M=E_K\cup U_0$ therefore gives $A_T=H_1(M;R)\cong H_1(E_K;k[t^{\pm1}])\otimes_{k[t^{\pm1}]}R$, $H_0(M;R)\cong R/(T^c-1)$, $H_2(M;R)\cong R/(T^c-1)$, and $H_i(M;R)=0$ for $i\ge3$. In particular, all $H_i(M;R)$ and hence all $H_i(W,M;R)$ are finitely generated torsion $R$-modules.

By topological Poincar\'e--Lefschetz duality with local coefficients~\cite[Theorem~A.15]{FNOP} and the universal coefficient theorem over the PID $R$ (in which all $\Hom_R(-,R)$ terms vanish by torsion), we have canonical $R$-module isomorphisms
\begin{equation}\label{eq:pl-duality}
\begin{gathered}
H_i(W;R)\cong D_R H_{3-i}(W,M;R),\qquad H_i(W,M;R)\cong D_R H_{3-i}(W;R),\\
A_T\cong D_R A_T
\end{gathered}
\end{equation}
for all $i\in\Z$. For $i\ge4$, $3-i<0$ immediately yields $H_i(W;R)=0$. In degree zero, $H_0(M;R)=R/(T^c-1)\to R/(T-1)=H_0(W;R)$ is surjective, so $H_0(W,M;R)=0$ and therefore $H_3(W;R)\cong D_R H_0(W,M;R)=0$. Moreover, under~\eqref{eq:pl-duality}, the boundary homomorphism $\partial_2\colon H_2(W,M;R)\to H_1(M;R)=A_T$ identifies up to sign with $D_R(i_*)\colon D_R(B)\to D_R(A_T)$. Factoring $i_*$ as $A_T\twoheadrightarrow I\hookrightarrow B$ and applying the exact functor $D_R$ gives $D_R(B)\twoheadrightarrow D_R(I)\hookrightarrow D_R(A_T)$, so
\[
\ker(i_*)=\im(\partial_2)\cong D_R(I).
\]
This yields~\eqref{eq:reciprocal-orders} and $\dim_k A_T=\dim_k\ker(i_*)+\dim_k I=2\dim_k I$.

(b) Under the hypothesis on $k$, $X$ is a $k$-homology ball and the image of $\Delta_K(t)\doteq\det(D-tD^{\mathsf{T}})$ in $k[t^{\pm1}]$ has the same breadth $2g$ as in $\Z[t^{\pm1}]$ (note $\Delta_K(t^{-1})\doteq\Delta_K(t)$, so its leading and trailing nonzero coefficients agree up to sign). Hence $\dim_k H_1(E_K;k[t^{\pm1}])=2g$, giving $\dim_k A_T=2cg$ and $\dim_k I=cg$. From the exact tail of the pair sequence,
\[
0 \to I \to B \to H_1(W,M;R) \to R/(T^c-1) \to R/(T-1) \to 0,
\]
counting $k$-dimensions gives $\dim_k H_1(W,M;R)=\dim_k B-\dim_k I+c-1=\dim_k B-cg+c-1$. By~\eqref{eq:pl-duality}, $\dim_k H_2(W;R)=\dim_k H_1(W,M;R)$ has the same value. Finally, since $H_i(W_\infty;k)=H_i(W;R)$ vanishes for $i\ge3$ and $\dim_k H_0(W_\infty;k)=1$, we obtain $\chi_k(W_\infty)=1-\dim_k B+(\dim_k B-cg+c-1)=c(1-g)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-gradient}]
Exclude the finite set of primes $\ell$ dividing $c$, the order of the torsion subgroup of $H_*(X;\Z)$, or the leading nonzero integer coefficient of $\Delta_K(t)$, so that Lemma~\ref{lem:disk-duality}(b) holds for $k=\F_\ell$.

Let $U\trianglelefteq N$ be any normal subgroup of finite $\ell$-power index $d=[N:U]=\ell^r$, and let $W_U\to W_\infty$ be the corresponding $d$-sheeted regular covering with deck group $\Pi=N/U$ and $\pi_1(W_U)=U$. By Shapiro's lemma, $H_i(W_U;\F_\ell)\cong H_i(W_\infty;\F_\ell[\Pi])$. Because $\Pi$ is a finite $\ell$-group and $\operatorname{char}(\F_\ell)=\ell$, every nonzero finite-dimensional $\F_\ell[\Pi]$-module has a nonzero $\Pi$-fixed vector (by induction using a central element of order $\ell$), so the regular module $\F_\ell[\Pi]$ admits a composition series $0=M_0\subset M_1\subset\dots\subset M_d=\F_\ell[\Pi]$ of length $d=[N:U]$ whose successive quotients $M_j/M_{j-1}\cong\F_\ell$ carry the trivial $N$-action. Applying the long exact homology sequences on $W_\infty$ inductively for $j=1,\dots,d$ and using Lemma~\ref{lem:disk-duality} for $H_*(W_\infty;\F_\ell)$ shows that $H_i(W_U;\F_\ell)$ is finite-dimensional over $\F_\ell$ for all $i$, vanishes for all $i\ge3$, and satisfies $\chi_{\F_\ell}(W_U)=[N:U]\chi_{\F_\ell}(W_\infty)=[N:U]c(1-g)$. Since $W_U$ is connected ($\dim_{\F_\ell}H_0(W_U;\F_\ell)=1$), $\dim_{\F_\ell}H_2(W_U;\F_\ell)\ge0$, and $H_1(U;\F_\ell)\cong H_1(W_U;\F_\ell)$, we obtain
\[
\begin{aligned}
\dim_{\F_\ell} H_1(U;\F_\ell) &= 1 + c(g-1)[N:U] + \dim_{\F_\ell} H_2(W_U;\F_\ell)\\
&\ge 1 + c(g-1)[N:U],
\end{aligned}
\]
establishing~\eqref{eq:betti-growth}.

Assume now that $g\ge2$. At $U=N$, $d_0:=\dim_{\F_\ell}H_1(N;\F_\ell)<\infty$ satisfies $d_0\ge 1+c(g-1)\ge2$. Choose elements $x_1,\dots,x_{d_0}\in N$ whose images form a basis of $H_1(N;\F_\ell)=N/[N,N]N^\ell$, and put $Q_0=\langle x_1,\dots,x_{d_0}\rangle\le N$. For every surjective homomorphism $f\colon N\twoheadrightarrow L$ onto a finite $\ell$-group $L$, we have $f(Q_0)=L$: otherwise $f(Q_0)$ would lie in a maximal subgroup $L'\subsetneq L$, which in a finite $\ell$-group is normal of index $\ell$, and the nontrivial character $N\to L/L'\cong\F_\ell$ would vanish on $x_1,\dots,x_{d_0}$ and hence on all of $N$, a contradiction.

Let $P=\varprojlim U'\backslash N$ be the pro-$\ell$ completion of $N$ as $U'$ ranges over normal subgroups of finite $\ell$-power index in $N$, with canonical map $\iota\colon N\to P$, and set $Q=\iota(Q_0)\le P$. Then $Q$ is finitely generated ($d(Q)\le d_0$) and dense in $P$. For every open normal subgroup $V\trianglelefteq P$, its preimage $U=\iota^{-1}(V)\trianglelefteq N$ has finite $\ell$-power index $[N:U]=[P:V]=[Q:Q\cap V]$, and $Q\cap V$ is dense in $V$. Every homomorphism $\alpha\colon U\to\F_\ell$ extends continuously to $V$: indeed, $K_0=\ker(\alpha)\trianglelefteq U$ has index dividing $\ell$, its normal core $U'=\bigcap_{n\in N}nK_0n^{-1}\trianglelefteq N$ is an intersection of at most $[N:U]$ conjugates in $U$ each normal of index dividing $\ell$, so $U/U'$ is a finite elementary abelian $\ell$-group, $[N:U']$ is a power of $\ell$, and $\alpha$ factors through the continuous quotient $P\twoheadrightarrow N/U'$. By density of $Q\cap V$ in $V$, a continuous map $V\to\F_\ell$ vanishing on $Q\cap V$ vanishes on $V$; thus restriction gives an injection $\Hom(U,\F_\ell)\hookrightarrow\Hom(Q\cap V,\F_\ell)$. Using~\eqref{eq:betti-growth}, the minimal generator number $d(Q\cap V)$ of the finite-index subgroup $Q\cap V\le Q$ satisfies
\begin{equation}\label{eq:q-rank}
\begin{aligned}
d(Q\cap V)\ &\ge\ \dim_{\F_\ell}\Hom(Q\cap V,\F_\ell)\\
&\ge\ \dim_{\F_\ell} H_1(U;\F_\ell)\ \ge\ 1 + c(g-1)[Q:Q\cap V].
\end{aligned}
\end{equation}
In particular, $P$ (and hence its dense subgroup $Q$) cannot be finite, since otherwise taking $V=\{1\}$ in~\eqref{eq:q-rank} would yield $0=d(\{1\})\ge 1+c(g-1)\ge2$.
The extension argument also identifies the continuous dual of $V$ with $\Hom(U,\F_\ell)$. Thus the pro-$\ell$ rank gradient, the infimum of $(d_{\rm top}(V)-1)/[P:V]$ over open normal subgroups, is at least $c(g-1)$ by the Frattini quotient formula. The discrete group to which we apply the amenability theorem below is $Q$, which need not be $N$.

Because $P=\overline{Q}$ is topologically generated by $d_0$ elements, for each integer $n\ge1$ there are only finitely many open normal subgroups of $P$ of index at most $\ell^n$; let $V_n\trianglelefteq P$ be their intersection. Then $V_1\ge V_2\ge\dots$ is a descending chain of open normal subgroups of $P$ with $\bigcap_{n=1}^\infty V_n=\{1\}$, so $Q_n:=Q\cap V_n$ is a descending chain of finite-index normal subgroups of the infinite finitely generated group $Q$ with $\bigcap_{n=1}^\infty Q_n=\{1\}$. By~\eqref{eq:q-rank}, its rank gradient satisfies
\[
\lim_{n\to\infty}\frac{d(Q_n)-1}{[Q:Q_n]}\ \ge\ c(g-1)\ \ge\ 1\ >\ 0.
\]
By Theorem~5 of Ab\'ert, Jaikin-Zapirain, and Nikolov~\cite[Theorem~5, preprint p.~3]{AJN}, an infinite finitely generated amenable group has rank gradient zero along every normal chain with trivial intersection. Hence $Q$ is nonamenable. Since $Q$ is a quotient of the subgroup $Q_0\le N\le G$ and amenability passes to subgroups and quotients, neither $N$ nor $G$ is amenable.
\end{proof}

\section{Two Heisenberg branches and class-three obstructions on disk groups}\label{sec:two-branches}

Throughout this section, let $K\subset S^3$ be an oriented knot satisfying~\eqref{eq:two-branch-hyp}, write $M=M_K=S^3_0(K)$, $N_M=\ker(\pi_1(M)\twoheadrightarrow\Z=\langle t\rangle)$, and $A=H_1(M;\Q[t^{\pm1}])$, and retain the groups $H_s=V_s\times Z_s$ and $\Gamma_s=H_s\rtimes\langle t\rangle$ ($s\in\{+,-\}$) of Theorem~\ref{thm:two-branches}. Because $\Delta_K(1)=1$, we have $\Delta_K(-1)\equiv\Delta_K(1)\equiv1\pmod2$, so $\Delta_K(-1)$ is an odd integer and in particular $\Delta_K(-1)\ne0$.

\begin{lemma}\leavevmode\label{lem:branch-uniqueness}
For each $s\in\{+,-\}$, $H^i(M;Z_s)=0$ for all $i\ge0$. Given a positive meridian $\mu_K\in\pi_1(M)$ and a nonzero $\Q[t^{\pm1}]$-homomorphism $\varpi\colon A\twoheadrightarrow V_s$, there exists a unique homomorphism $\phi_s\colon\pi_1(M)\to\Gamma_s$ lifting $(\varpi,\epsilon_M)\colon\pi_1(M)\to V_s\rtimes\langle t\rangle$ and satisfying $\phi_s(\mu_K)=t$. Changing $\varpi$ or the meridian representative replaces $\phi_s$ by its composite with an automorphism of $\Gamma_s$ over $\langle t\rangle$.
\end{lemma}

\begin{proof}
The deck generator $t$ of $M_\infty\to M$ acts on the homology modules $H_0(M_\infty;\Q)\cong\Q$, $H_1(M_\infty;\Q)=A$, and $H_2(M_\infty;\Q)\cong\Q$ so that $t+1$ is invertible on all three (acting as $2$ in degrees $0$ and $2$, and invertibly on $A$ since $\Delta_K(-1)\ne0$). Because $\pi_1(M)\twoheadrightarrow\langle t\rangle$ acts on $Z_s$ by $-1$, the combined action of the infinite cyclic cover generator on $H^*(M_\infty;Z_s)$ is $-t^*$, so $(-t^*)-1=-(t^*+1)$ is invertible in all degrees. The Milnor cyclic-cover cohomology exact sequence therefore gives $H^i(M;Z_s)=0$ for all $i\ge0$.

Attaching cells of dimension at least three to $M$ to build a $K(\pi_1(M),1)$ shows that $H^2(\pi_1(M);Z_s)\hookrightarrow H^2(M;Z_s)=0$. Hence $(\varpi,\epsilon_M)\colon\pi_1(M)\to V_s\rtimes\langle t\rangle$ lifts to $\Gamma_s$. If a lift sends $\mu_K$ to $(0,z_0)t$ with $z_0\in Z_s$, conjugating by $(0,-\tfrac12 z_0)\in Z_s$ (using $t-1=-2$ on $Z_s$) normalizes the image of $\mu_K$ to $t$ without altering the induced projection to $V_s\rtimes\langle t\rangle$. Any two lifts normalized by $\mu_K\mapsto t$ restrict on $N_M$ to maps differing by a $t$-equivariant homomorphism $N_M\to Z_s$; this factors through $A\to Z_s$, which vanishes because $t+1$ is invertible on $A$ and zero on $Z_s$. Thus $\phi_s$ is unique for fixed $(\varpi,\mu_K)$. Changing $\mu_K$ within its coset $\mu_K N_M$ conjugates $\phi_s$ in $\Gamma_s$ (as $t-1$ is invertible on $V_s$ and $Z_s$), while any other nonzero $\Q[t^{\pm1}]$-projection $\varpi'\colon A\twoheadrightarrow V_s$ on the simple multiplicity-one primary block of $p_s$ has the form $u\varpi$ for a unit $u\in V_s^\times$, inducing the automorphism $(x,a,t^k)\mapsto(ux,(\Lambda^2 u)(a),t^k)$ of $\Gamma_s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-branches}\textup{(a)}]
Existence and uniqueness of $\phi_\pm$ are proved in Lemma~\ref{lem:branch-uniqueness}. Suppose $K$ bounds a locally flat disk $D$ in a $\Z/2$-homology ball $X$. By Definition~\ref{def:conventions}, the meridian index $c>0$ is odd. Apply Lemma~\ref{lem:disk-duality}(a) with $k=\Q$ and $R=\Q[T^{\pm1}]$, where $A_T=A\otimes_{\Q[t^{\pm1}]}\Q[T^{\pm1}]$ ($t\mapsto T^c$), $B=H_1(W;R)$, and $I=\im(A_T\to B)$.

Since $p_+$ and $p_-$ are distinct irreducibles over $\Q$ with $p_\pm(0)\ne0$, the polynomials $p_+(T^c)$ and $p_-(T^c)$ are coprime and squarefree over $\Q$, and they divide $\Delta_K(T^c)$ to multiplicity one. For any root $l\in\C^\times$ of $p_+(T^c)p_-(T^c)$, let $h\in\Q[T]$ be its minimal polynomial over $\Q$, and put $\bar{h}(T)=h(T^{-1})$. If $\bar{h}\doteq h$, then by~\eqref{eq:reciprocal-orders} the factor $h$ would divide $\ord_R(A_T)\doteq\ord_R(I)\overline{\ord_R(I)}$ to even multiplicity, contradicting $\ord_h(\Delta_K(T^c))=1$ (any irreducible factor of $\Delta_K$ sharing the $c$-th power $l^c$ with $p_s$ must be associate to $p_s$, which has multiplicity one in $\Delta_K$). Hence $\bar{h}\not\doteq h$, and by~\eqref{eq:reciprocal-orders} exactly one of $h$ or $\bar{h}$ divides $\ord_R(I)$. Equivalently, for every root $l$ of $p_+(T^c)p_-(T^c)$, exactly one of $l$ or $l^{-1}$ occurs in the set $\mathcal{S}$ of eigenvalues of $T$ on $I\otimes_\Q\C$.

For each root $r$ of $p_s$, there are $c$ distinct roots $l$ of $T^c=r$; by $\mathrm{Gal}(\overline{\Q}/\Q)$-invariance of $\mathcal{S}$, the cardinality $n_s=|\{l\in\mathcal{S}:l^c=r\}|$ depends only on $s\in\{+,-\}$. Because $l\mapsto l^{-1}$ bijects the $c$ roots over a root $r$ of $p_+$ with the $c$ roots over the root $r^{-1}$ of $p_-$, we have $n_++n_-=c$. Since $c$ is odd, we may choose $s\in\{+,-\}$ with $n_s>c/2$ (for $c=1$, this selects the unique branch with $n_s=1$).

Let $V$ be the $p_s(T^c)$-primary part of $B$ (including any higher Jordan blocks), and let $I_V\subset V$ be the image of the $p_s(T^c)$-primary summand $V_s\otimes_{\Q[t^{\pm1}]}R$ of $A_T$. Identify $V_s$ with the corresponding summand of $A$ by inverting the prescribed primary projection there. The image of $V_s\otimes 1$ generates $I_V$ over $R$, so its projection to every surviving eigenline after extension of scalars is nonzero. Since $t=T^c$, only the line of eigenvalue $l^c$ in $V_s$ can contribute to the line of eigenvalue $l$. As $V_s$ is simple and $n_s>0$, the composite $V_s\to V_s\otimes 1\subset A_T\to I_V\subset V$ is an injective $\Q$-linear map $j\colon V_s\hookrightarrow V$ intertwining $t$ with $T^c$. Let $C\subset\Lambda^2_\Q V$ be the generalized $(-1)$-eigenspace of $\Lambda^2 T$, with equivariant primary projection $\pi\colon\Lambda^2_\Q V\to C$. We verify that
\begin{equation}\label{eq:wedge-compat}
\begin{gathered}
\pi\circ\Lambda^2 j\big|_{Z_s}\colon Z_s\longrightarrow C\quad\text{is injective,\quad and}\\
\pi\bigl(j(x)\wedge j(y)\bigr)=\pi\bigl((\Lambda^2 j)(\pi_s(x\wedge y))\bigr)
\end{gathered}
\end{equation}
for all $x,y\in V_s$. Over $\C$, let $\{v_r:p_s(r)=0\}$ be an eigenbasis of $V_s\otimes_\Q\C$ ($t v_r=r v_r$). Note that $r\ne -r^{-1}$ for every root $r$ of $p_s$, since $r=-r^{-1}$ would give $r=\pm i$ and $p_s(t)\doteq t^2+1\doteq p_s(t^{-1})$, contradicting~\eqref{eq:two-branch-hyp}. Thus $Z_s\otimes_\Q\C$ has a basis consisting of the wedges $v_r\wedge v_{-1/r}$ over unordered root pairs $\{r,-1/r\}$ of $p_s$. Above $r$, write $l_1,\dots,l_c$ for the $c$ roots of $T^c=r$, and put $l'_i=-l_i^{-1}$; since $c$ is odd, $(l'_i)^c=(-1)^c r^{-1}=-r^{-1}$, so $l'_1,\dots,l'_c$ are the $c$ roots above $-1/r$. In $I_V\otimes_\Q\C$ (which is $T$-semisimple), let $J_r=\{i:l_i\in\mathcal{S}\}$ and $J'_{-1/r}=\{k:l'_k\in\mathcal{S}\}$, with corresponding $T$-eigenvectors $\bar{e}_{l_i}$ and $\bar{e}_{l'_k}$ normalized so that $j(v_r)=\sum_{i\in J_r}\bar{e}_{l_i}$ and $j(v_{-1/r})=\sum_{k\in J'_{-1/r}}\bar{e}_{l'_k}$. On $\bar{e}_{l_i}\wedge\bar{e}_{l'_k}$, $\Lambda^2 T$ acts by $l_i l'_k=-l_i/l_k$, which equals $-1$ if and only if $i=k$. Hence
\[
\pi\bigl(j(v_r)\wedge j(v_{-1/r})\bigr) = \sum_{i\in J_r\cap J'_{-1/r}} \bar{e}_{l_i}\wedge\bar{e}_{l'_i}.
\]
Because $|J_r|=n_s>c/2$ and $|J'_{-1/r}|=n_s>c/2$ inside $\{1,\dots,c\}$, their intersection has size $|J_r\cap J'_{-1/r}|\ge 2n_s-c\ge1$. Distinct pairs $\{r,-1/r\}$ involve disjoint sets of eigenvalues in $\mathcal{S}$, so the images $\pi(j(v_r)\wedge j(v_{-1/r}))$ are nonzero and linearly independent in $C\otimes_\Q\C$, proving injectivity on $Z_s$. Moreover, if $r_1 r_2\ne -1$, then for any $c$-th roots $l_{1,i}$ of $r_1$ and $l_{2,k}$ of $r_2$, $(l_{1,i}l_{2,k})^c=r_1 r_2\ne -1=(-1)^c$, so $l_{1,i}l_{2,k}\ne -1$ and $\pi(j(v_{r_1})\wedge j(v_{r_2}))=0=\pi((\Lambda^2 j)(\pi_s(v_{r_1}\wedge v_{r_2})))$. This proves both parts of~\eqref{eq:wedge-compat}.

Form $P=V\times C$ with multiplication $(v,w)(v',w')=(v+v',w+w'+\tfrac12\pi(v\wedge v'))$, and put $\Gamma_D=P\rtimes\langle T\rangle$. The filtration $1\trianglelefteq C\trianglelefteq P\trianglelefteq\Gamma_D$ has torsion-free abelian quotients $C$, $V$, and $\Z$, so $\Gamma_D$ is poly-torsion-free-abelian (PTFA), and by~\eqref{eq:wedge-compat} the assignment $(x,a,t^k)\mapsto(j(x),\pi((\Lambda^2 j)(a)),T^{ck})$ is an injective group homomorphism $\iota\colon\Gamma_s\hookrightarrow\Gamma_D$. This only uses an injection. For example the simple submodule $(p)/(p^2)$ in $\Q[t^{\pm1}]/(p^2)$ is killed by every module map to $\Q[t^{\pm1}]/(p)$, so an equivariant retraction would require additional information.

To extend $\iota\circ\phi_s$ over $W$, observe that $\epsilon_W$ classifies a map $W\to S^1$ that is an $\F_2$-homology equivalence, and lifting to double covers preserves $\F_2$-homology equivalences via the two-step trivial filtration of $\F_2[\Z/2]$. Hence the double cyclic cover $W_2$ of $W$ has $H_*(W_2;\F_2)\cong H_*(S^1;\F_2)$, and therefore $H_*(W_2;\Q)\cong H_*(S^1;\Q)$ by finite generation of integral homology. Splitting rational homology of $W_2$ into $+1$ and $-1$ eigenspaces of $T$ yields $H_*(W;\Q[T^{\pm1}]/(T+1))=0$. The sign system is self-dual, hence acyclic also in cohomology. Because $C$ has a finite filtration with quotients isomorphic to $\Q[T^{\pm1}]/(T+1)$, we obtain $H^2(\pi_1(W);C)\hookrightarrow H^2(W;C)=0$. Thus the natural map $\pi_1(W)\to V\rtimes\langle T\rangle$ (obtained by splitting $\epsilon_W$ and projecting $N_{\mathrm{ab}}\otimes\Q=B$ onto $V$) lifts to a homomorphism $\Phi\colon\pi_1(W)\to\Gamma_D$. Since $p_s(1)\ne0$ and $(-1)^c=-1\ne1$, the operator $T^c-1$ is invertible on both $V$ and $C$; conjugating $\Phi$ within $P$ therefore normalizes $\Phi(\mu_K)=T^c$. On $M=\partial W$, both $\Phi|_{\pi_1(M)}$ and $\iota\circ\phi_s$ lift the same map $\pi_1(M)\to j(V_s)\rtimes\langle T^c\rangle$ and send $\mu_K$ to $T^c$; their difference on $N_M$ is a $T^c$-equivariant homomorphism $A\to C$, which vanishes because $T^c+1=t+1$ is invertible on $A$ while $T+1$ (and hence $T^c+1$, as $c$ is odd) is nilpotent on $C$. Thus $\Phi|_{\pi_1(M)}=\iota\circ\phi_s$. Theorem~2.1 of Cochran, Harvey, and Leidy~\cite{CHL} (extending~\cite[Theorem~4.2]{COT} to rational homology balls) and invariance under group injections~\cite[Proposition~5.13]{COT} now give $\rhot(M,\phi_s)=\rhot(M,\iota\circ\phi_s)=\rhot(\partial W,\Phi)=0$.
\end{proof}

We now turn to the quadratic case $\deg p_+=2$ of Theorem~\ref{thm:two-branches}(b). Writing $p_s(t)=a_0 t^2+b_0 t+c_0$ with $a_0\ne0$, the conditions $p_s(-t^{-1})\doteq p_s(t)\not\doteq p_s(t^{-1})$ force $b_0\ne0$ and $c_0=-a_0$, so $\det(t|_{V_s})=-1$. Consequently $\Lambda^2 t=-1$ on the one-dimensional space $\Lambda^2_\Q V_s$, so $Z_s=\Lambda^2_\Q V_s$, $\pi_s=\id$, and $H_s=V_s\times Z_s$ is the three-dimensional rational Heisenberg group. Choosing a $\Q$-basis $x,y$ of $V_s$ and setting $z=[x,y]=x\wedge y\in Z_s$, the subgroup $\langle x,y,z\rangle\subset H_s$ is the fundamental group of an oriented circle bundle $N_1$ of Euler number~$1$ over $T^2$ (Lemma~\ref{lem:circle-bundle}). For any finite-dimensional $\Q$-vector space $W_0$ and $d\ge1$, write $\flie_d(W_0)=\bigoplus_{j=1}^d\lie_j(W_0)$ for the free $d$-step nilpotent $\Q$-Lie algebra on $W_0$ graded by bracket length, and $F_d(W_0)$ for the corresponding nilpotent group under the Baker--Campbell--Hausdorff product.

\begin{lemma}\leavevmode\label{lem:class-three}
Assume $\deg p_+=2$ and fix $s\in\{+,-\}$. Then $H_3(\Gamma_s;\Q)$ is one-dimensional over $\Q$, spanned by the image $[N_1]$ of the lattice bundle $N_1$. Writing $(\phi_s)_*[M]=a_s[N_1]$ in $H_3(\Gamma_s;\Q)$, the condition $a_s=0$ is independent of the choice of basis of $V_s$ and holds if and only if $\phi_s\colon\pi_1(M)\to\Gamma_s$ lifts to $F_3(V_s)\rtimes\langle t\rangle$.
\end{lemma}

\begin{proof}
As an abelian group, $\Q^d=\bigcup_{m\ge1}\frac{1}{m!}\Z^d$ is a filtered union of free abelian groups of rank $d$, so $H_k(W_0;\Q)\cong\Lambda^k_\Q W_0$ for every finite-dimensional $\Q$-vector space $W_0$. In the Hochschild--Serre spectral sequence $E^2_{p,q}=H_p(V_s;H_q(Z_s;\Q))\Rightarrow H_{p+q}(H_s;\Q)$ of the central extension $1\to Z_s\to H_s\to V_s\to1$, we have $E^2_{p,q}=0$ outside $0\le p\le2$ and $0\le q\le1$, and the sole $d^2$ differential $d^2_{2,0}\colon\Lambda^2_\Q V_s\to Z_s=\Lambda^2_\Q V_s$ is the commutator isomorphism. Hence $H_1(H_s;\Q)\cong V_s$, $H_2(H_s;\Q)\cong V_s\otimes_\Q Z_s$ (on which $t$ acts as $-t|_{V_s}$), and $H_3(H_s;\Q)\cong\Lambda^2_\Q V_s\otimes_\Q Z_s$ is one-dimensional, spanned by $[N_1]$ (changing the basis of $V_s$ by $g\in\GL(V_s)$ scales $[N_1]$ by $(\det g)^2>0$). Since $\Delta_K(-1)\ne0$, $1$ is not an eigenvalue of $-t|_{V_s}$, so $t-1$ is invertible on $H_2(H_s;\Q)$, whereas $t$ acts on $H_3(H_s;\Q)$ by $(\det t|_{V_s})(-1)=(-1)(-1)=+1$. The Wang exact sequence for $\Gamma_s=H_s\rtimes\langle t\rangle$ therefore yields $H_3(H_s;\Q)\xrightarrow{\sim}H_3(\Gamma_s;\Q)=\Q[N_1]$.

On two generators, the degree-three Lie component $L_s:=\lie_3(V_s)=[V_s,\Lambda^2_\Q V_s]$ is isomorphic to $V_s\otimes_\Q Z_s$, giving a central extension $1\to L_s\to F_3(V_s)\to H_s\to1$ equivariant under $t$ and hence a group extension
\[
1\longrightarrow L_s\longrightarrow F_3(V_s)\rtimes\langle t\rangle\longrightarrow \Gamma_s\longrightarrow 1
\]
classified by a class $e_s\in H^2(\Gamma_s;L_s)$ (where $H_s$ acts trivially on $L_s$ and $t$ acts by $-t|_{V_s}$). Because $H^2(\pi_1(M);L_s)\hookrightarrow H^2(M;L_s)$, $\phi_s$ lifts to $F_3(V_s)\rtimes\langle t\rangle$ if and only if $\phi_s^*(e_s)=0$ in $H^2(M;L_s)$.

Let $L_s^*=\Hom_\Q(L_s,\Q)$ carry the contragredient $\Gamma_s$-action. Because $\det(t|_{V_s})=-1$, the nondegenerate pairing $V_s\times(V_s\otimes_\Q Z_s)\to(\Lambda^2_\Q V_s)^{\otimes2}\cong\Q$ given by $(v,w\otimes\omega)\mapsto(v\wedge w)\otimes\omega$ satisfies $(tv\wedge tw)\otimes(-\omega)=-(v\wedge w)\otimes(-\omega)=(v\wedge w)\otimes\omega$, providing a $\Q[t^{\pm1}]$-module isomorphism $V_s\xrightarrow{\sim}L_s^*$. Since $t-1$ is invertible on $V_s$, inflation-restriction gives
\[
H^1(\Gamma_s;L_s^*)\cong\Hom_{\Q[t^{\pm1}]}(V_s,L_s^*),\qquad H^1(M;L_s^*)\cong\Hom_{\Q[t^{\pm1}]}(A,L_s^*).
\]
Because $L_s^*\cong V_s$ is simple and $\ord_{p_s}\Delta_K=1$, every $\Q[t^{\pm1}]$-map $A\to L_s^*$ factors uniquely through $V_s$, so $\phi_s^*\colon H^1(\Gamma_s;L_s^*)\to H^1(M;L_s^*)$ is an isomorphism. By twisted Poincar\'e duality on the closed oriented three-manifold $M$, $\phi_s^*(e_s)=0$ in $H^2(M;L_s)$ if and only if $\langle\phi_s^*(u)\smile\phi_s^*(e_s),[M]\rangle=\langle u\smile e_s,(\phi_s)_*[M]\rangle=0$ for all $u\in H^1(\Gamma_s;L_s^*)$. Since $(\phi_s)_*[M]=a_s[N_1]$, it remains only to verify that $\langle u\smile e_s,[N_1]\rangle\ne0$ for some $u\in H^1(\Gamma_s;L_s^*)$. On the aspherical lattice three-manifold $N_1$, any lifts $\tilde{x},\tilde{y}\in F_3(V_s)$ of $x,y$ satisfy $[\tilde{x},[\tilde{x},\tilde{y}]]=[x,[x,y]]\ne0$ in $L_s$, violating $[x,z]=1$ in $\pi_1(N_1)$; hence $e_s|_{N_1}\ne0$ in $H^2(N_1;L_s)$. By untwisted Poincar\'e duality on $N_1$, the linear functional $w\mapsto\Phi(w):=\langle w|_{N_1}\smile e_s|_{N_1},[N_1]\rangle$ on $W_1:=H^1(H_s;L_s^*)=\Hom_\Q(V_s,L_s^*)$ is nonzero. Because $e_s$ and $[N_1]\in H_3(H_s;\Q)$ are $t$-invariant, $\Phi(t\cdot w)=\Phi(w)$ for all $w\in W_1$, so $\Phi$ vanishes on $(t-1)W_1$. Since $p_s$ is irreducible over $\Q$, $t$ acts semisimply on $V_s$ and hence on $W_1=W_1^{t=1}\oplus(t-1)W_1$; thus $\Phi$ restricts nontrivially to $W_1^{t=1}=H^1(\Gamma_s;L_s^*)$, completing the proof.
\end{proof}

To isolate the Lie-algebraic elimination step in Theorem~\ref{thm:two-branches}(b), we record a general cyclic-shift lemma inside a free Lie algebra.

\begin{lemma}\leavevmode\label{lem:cyclic-shift}
Let $I\subset B$ be finite-dimensional $\Q$-vector spaces, let $e_1,\dots,e_g$ be a basis of $I$, and let $d\ge2$. If elements $Z_1,\dots,Z_g\in\lie_d(B)$ satisfy $\sum_{i=1}^g [e_i,Z_i]\in\lie_{d+1}(I)$, then $Z_i\in\lie_d(I)$ for every $i=1,\dots,g$.
\end{lemma}

\begin{proof}
Embed the free Lie algebra $\flie_{d+1}(B)$ into the truncated tensor algebra $\bigoplus_{j=1}^{d+1} B^{\otimes j}$, where $[u,v]=u\otimes v-v\otimes u$. Put $P=\sum_{i=1}^g e_i\otimes Z_i\in B^{\otimes(d+1)}$, and let $\sigma\colon B^{\otimes(d+1)}\to B^{\otimes(d+1)}$ be the cyclic shift $\sigma(b_0\otimes b_1\otimes\dots\otimes b_d)=b_1\otimes\dots\otimes b_d\otimes b_0$. Then $\sigma(e_i\otimes Z_i)=Z_i\otimes e_i$, so
\[
P-\sigma(P)=\sum_{i=1}^g (e_i\otimes Z_i - Z_i\otimes e_i)=\sum_{i=1}^g [e_i,Z_i]\in I^{\otimes(d+1)}.
\]
Extend $e_1,\dots,e_g$ to a basis $w_1,\dots,w_n$ of $B$ with $w_i=e_i$ for $1\le i\le g$, and expand $P=\sum_\alpha c_\alpha w_{\alpha_0}\otimes\dots\otimes w_{\alpha_d}$. Because $P\in I\otimes B^{\otimes d}$, we have $c_\alpha=0$ whenever $\alpha_0>g$. If an index tuple $\alpha=(\alpha_0,\dots,\alpha_d)$ contains at least one entry $\alpha_k>g$, then every tuple in the cyclic orbit of $\alpha$ also contains an entry $>g$; since $P-\sigma(P)\in I^{\otimes(d+1)}$, the coefficients $c_\alpha$ are constant along that cyclic orbit. Rotating $\alpha_k>g$ into the initial position shows $c_\alpha=0$. Hence $P\in I^{\otimes(d+1)}$, so linear independence of $e_1,\dots,e_g$ gives $Z_i\in\lie_d(B)\cap I^{\otimes d}$ for each $i$. Choosing a linear retraction $\pi_0\colon B\twoheadrightarrow I$ and applying the induced Lie retraction $\flie_d(B)\twoheadrightarrow\flie_d(I)$ yields $Z_i=\pi_0^{\otimes d}(Z_i)\in\lie_d(I)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-branches}\textup{(b)}]
The characterization of $a_s=0$ is Lemma~\ref{lem:class-three}. Assume now that $a_+a_-\ne0$ and that $K$ bounds a locally flat disk $D$ in an integral homology ball $X$ ($c=1$). By the proof of Theorem~\ref{thm:two-branches}(a) for $c=1$, exactly one of $p_+$ or $p_-$—say $p_s$—divides $\ord_{\Q[t^{\pm1}]}(I)$ (with multiplicity one), while $p_{-s}$ divides $\ker(A\to B)$ and satisfies $\gcd(\ord_{\Q[t^{\pm1}]}(I),p_{-s})=1$.

For~(i), let $V$ be the $p_s$-primary summand of $B$ and $j\colon V_s\hookrightarrow V$ the surviving simple boundary image. If $j(V_s)\not\subset p_s V$, then the composite $V_s\xrightarrow{j}V\twoheadrightarrow V/p_s V$ is nonzero; since $V/p_s V$ is a vector space over the field $V_s=\Q[t^{\pm1}]/(p_s)$, choosing a $V_s$-linear functional gives a $\Q[t^{\pm1}]$-equivariant retraction $V\twoheadrightarrow V_s$ (and hence $B\twoheadrightarrow V_s$) extending the primary projection on $A$. Repeating the central lift of Theorem~\ref{thm:two-branches}(a) directly on $V_s\times Z_s$ (since $H^2(W;Z_s)=0$) would extend $\phi_s\colon\pi_1(M)\to\Gamma_s$ itself across $\pi_1(W)$ to the compact four-manifold $W$ with $\partial W=M$, forcing $(\phi_s)_*[M]=0$ in $H_3(\Gamma_s;\Q)$ and $a_s=0$, contradicting $a_+a_-\ne0$. Thus $j(V_s)\subset p_s V\subset p_s B$. On every complementary primary summand of $B$, multiplication by $p_s$ is invertible, giving the assertion for the full boundary image. Consequently $p_s^2\mid\ord_{\Q[t^{\pm1}]}(V)\mid\ord_{\Q[t^{\pm1}]}(B)$, $A\to B$ cannot be surjective (since $\ord_{p_s}(A)=1$), and $K$ is not homotopy ribbon (a surjection $\pi_1(S^3\setminus K)\twoheadrightarrow\pi_1(W)$ over $\Z$ would surject on cyclic kernels and hence on rational Alexander modules).

For~(ii), suppose toward a contradiction that $H_2(W_\infty;\Q)\to H_2(N/\gamma_3 N;\Q)$ is zero. By Hopf's exact sequence $\pi_2(W_\infty)\to H_2(W_\infty;\Z)\twoheadrightarrow H_2(N;\Z)\to0$ tensored with $\Q$, the map $H_2(N;\Q)\to H_2(N/\gamma_3 N;\Q)$ is also zero. Consider the abelianization $q_1\colon N\to B=H_1(N;\Q)$. The central extension $1\to\Lambda^2_\Q B\to F_2(B)\to B\to1$ has trivial $B$-action on the $\Q$-vector space $\Lambda^2_\Q B$, and $q_1$ factors through $N\twoheadrightarrow N/\gamma_3 N\to B$; by the universal coefficient theorem over $\Q$, $H^2(N/\gamma_3 N;\Lambda^2_\Q B)\to H^2(N;\Lambda^2_\Q B)$ is dual to $H_2(N;\Q)\to H_2(N/\gamma_3 N;\Q)$ and therefore vanishes. Thus $q_1$ lifts to a homomorphism $f_2\colon N\to F_2(B)$. Because $F_2(B)$ has nilpotency class two, $f_2$ automatically kills $\gamma_3 N$ and factors through $N/\gamma_3 N$; the same universal coefficient vanishing for $1\to\lie_3(B)\to F_3(B)\to F_2(B)\to1$ therefore lifts $f_2$ to a homomorphism $f_3\colon N\to F_3(B)$.

Let $\tau_\mu\colon N\to N$ be conjugation by $\mu_K\in G$, inducing $t_B\in\GL(B)$ on $B$. Starting from the free automorphism $\alpha_1\in\Aut(F_3(B))$ acting as $t_B$ on the generating space $B\subset\flie_3(B)$, the discrepancy $n\mapsto\alpha_1(f_3(n))^{-1}f_3(\tau_\mu(n))\bmod\lie_3(B)$ takes values in the center $\Lambda^2_\Q B$ of $F_2(B)$, hence is a homomorphism $N\to\Lambda^2_\Q B$ factoring through a linear map $\bar{\delta}_2\colon B\to\Lambda^2_\Q B$. Modifying $\alpha_1$ on generators by $b\mapsto t_B(b)+\bar{\delta}_2(b)$ aligns the two maps modulo $\lie_3(B)$, and repeating once on the central layer $\lie_3(B)$ produces an endomorphism $\alpha_3$ of $F_3(B)$ satisfying $\alpha_3\circ f_3=f_3\circ\tau_\mu$. Since $\alpha_3$ induces $t_B\in\GL(B)$ on $F_3(B)_{\mathrm{ab}}=B$ and $F_3(B)$ is nilpotent, $\alpha_3\in\Aut(F_3(B))$.

Let $M_\infty$ be the infinite cyclic cover of $M$ and $P_0=\pi_1(M_\infty)$, with inclusion-induced homomorphism $\iota_0\colon P_0\to N$. On $H_2(M_\infty;\Q)\cong\Q$ we have $t-1=0$, whereas on the finite-dimensional space $H_2(W_\infty;\Q)$ the Wang sequence $H_2(W_\infty;\Q)\xrightarrow{t-1}H_2(W_\infty;\Q)\to H_2(W;\Q)=0$ shows that $t-1$ is invertible. Thus $H_2(M_\infty;\Q)\to H_2(W_\infty;\Q)$ is zero. Because $H_2(M_\infty;\Q)\twoheadrightarrow H_2(P_0;\Q)$ is surjective by Hopf's theorem, $(\iota_0)_*\colon H_2(P_0;\Q)\to H_2(N;\Q)$ is zero. Pulling the central extension $1\to\lie_4(B)\to F_4(B)\to F_3(B)\to1$ back along $f_3\circ\iota_0$ therefore gives zero obstruction in $H^2(P_0;\lie_4(B))$, lifting $f_3\circ\iota_0$ to a homomorphism $\tilde{f}_4\colon P_0\to F_4(B)$.

Let $\widehat{R}_0\subset M_\infty$ be a lift of a capped Seifert surface of genus $g_S$ for $K$, with surface generators $\alpha_1,\beta_1,\dots,\alpha_{g_S},\beta_{g_S}\in P_0$ satisfying $\prod_{m=1}^{g_S}[\alpha_m,\beta_m]=1$ in $P_0$. The capped surface generates $H_2(M_\infty;\Q)$, since in the cyclic-cover exact sequence its class is the image of $[M]$ under the connecting map (cut a fundamental domain along the surface). The cover has finite-dimensional rational homology by the Alexander calculation and duality, and the closed three-manifold is triangulable. By Milnor's duality theorem for the closed three-manifold $M$~\cite[Theorem on p.~123 and proof on p.~126]{Mil}, the skew-symmetric cup pairing $(\xi,\eta)\mapsto\langle\xi\smile\eta,[\widehat{R}_0]\rangle=(\xi\wedge\eta)(\Omega)$ on $H^1(M_\infty;\Q)=A^*$, represented by $\Omega=\sum_{m=1}^{g_S}[\alpha_m]\wedge[\beta_m]\in\Lambda^2_\Q A$, is nondegenerate. Applying $f_2\circ\iota_0\colon P_0\to F_2(B)$ to $\prod_{m=1}^{g_S}[\alpha_m,\beta_m]=1$ kills the image of $\Omega$ in $\Lambda^2_\Q I\subset\Lambda^2_\Q B$. Since $\dim_\Q I=\tfrac12\dim_\Q A=g$ by Lemma~\ref{lem:disk-duality}(b), $(\ker(A\twoheadrightarrow I))^\circ\subset A^*$ is Lagrangian, so we may choose a symplectic basis $u_1,\dots,u_g,v_1,\dots,v_g$ of $A$ with $\Omega=\sum_{i=1}^g u_i\wedge v_i$, $v_1,\dots,v_g$ spanning $\ker(A\twoheadrightarrow I)$, and the images $e_1,\dots,e_g$ of $u_1,\dots,u_g$ forming a basis of $I\subset B$.

Let $J\subset\flie_4(B)$ be the $\Q$-Lie subalgebra generated by $\{\log\tilde{f}_4(\gamma):\gamma\in P_0\}$. By the Baker--Campbell--Hausdorff formula, $\gamma\mapsto\log\tilde{f}_4(\gamma)\bmod[J,J]$ induces a surjective linear map $A\twoheadrightarrow J/[J,J]$. Choose elements $X_i,Y_i\in J$ mapping to the images of $u_i,v_i$ in $J/[J,J]$; because $J$ is nilpotent, $X_1,\dots,X_g,Y_1,\dots,Y_g$ generate $J$ as a $\Q$-Lie algebra, and their degree-one components in $B$ are $e_1,\dots,e_g$ and $0,\dots,0$ respectively. Extending $e_1,\dots,e_g$ to a basis of $B$ and applying the free Lie automorphism $\Theta\in\Aut(\flie_4(B))$ sending $X_i\mapsto e_i$ and fixing the complementary basis elements (so $\Theta$ is the identity on degree one), we replace $X_i$ by $e_i$ and $Y_i$ by $\tilde{Y}_i:=\Theta(Y_i)=\tilde{Y}_{i,2}+\tilde{Y}_{i,3}+\tilde{Y}_{i,4}\in\bigoplus_{d=2}^4\lie_d(B)$. Writing each $\Theta(\log\tilde{f}_4(\alpha_m))$ and $\Theta(\log\tilde{f}_4(\beta_m))$ as the combination of $\{e_i,\tilde{Y}_i\}$ with coefficients of the corresponding class in the basis $\{u_i,v_i\}$ of $A$ modulo $[\Theta(J),\Theta(J)]$, expanding $\prod_{m=1}^{g_S}[\tilde{f}_4(\alpha_m),\tilde{f}_4(\beta_m)]=1$ in $\flie_4(B)$ yields
\begin{equation}\label{eq:surface-lie}
0 = \sum_{i=1}^g [e_i,\tilde{Y}_i] + W_{\ge3}(e_1,\dots,e_g,\tilde{Y}_1,\dots,\tilde{Y}_g),
\end{equation}
where $W_{\ge3}$ is a $\Q$-linear combination of Lie brackets of length at least three in $\{e_i,\tilde{Y}_j\}$. Any bracket of length at least three containing at least one $\tilde{Y}_j$ (which has degree $\ge2$) has total degree at least $2+1+1=4$ in $\flie_4(B)$; hence in degree three of~\eqref{eq:surface-lie}, $W_{\ge3}$ contributes only brackets in $\{e_1,\dots,e_g\}$ alone, giving $\sum_{i=1}^g[e_i,\tilde{Y}_{i,2}]\in\lie_3(I)$. Lemma~\ref{lem:cyclic-shift} with $d=2$ implies $\tilde{Y}_{i,2}\in\lie_2(I)$ for all $i$. Consequently, the degree-four part of every term of $W_{\ge3}$ is built solely from $\{e_i\}$ and $\{\tilde{Y}_{j,2}\subset\lie_2(I)\}$, hence lies in $\lie_4(I)$; taking degree four of~\eqref{eq:surface-lie} gives $\sum_{i=1}^g[e_i,\tilde{Y}_{i,3}]\in\lie_4(I)$, and Lemma~\ref{lem:cyclic-shift} with $d=3$ implies $\tilde{Y}_{i,3}\in\lie_3(I)$ for all $i$.

Projecting $\Theta$ to $\bar{\Theta}\in\Aut(\flie_3(B))$, the $\Q$-Lie subalgebra $J_3\subset\flie_3(B)$ generated by $\{\log f_3(\iota_0(\gamma)):\gamma\in P_0\}$ satisfies $\bar{\Theta}(J_3)=\flie_3(I)$, as it is generated by $e_1,\dots,e_g\in I$ and $\tilde{Y}_{i,2}+\tilde{Y}_{i,3}\in\lie_2(I)\oplus\lie_3(I)$. Because $\tau_\mu(\iota_0(P_0))=\iota_0(P_0)$ and $\alpha_3\circ f_3=f_3\circ\tau_\mu$, the conjugated automorphism $\beta:=\bar{\Theta}\circ\alpha_3\circ\bar{\Theta}^{-1}$ preserves $\flie_3(I)$ and induces $t_I=t_B|_I$ on $I$. Let $\varpi_s\colon I\twoheadrightarrow V_s$ be the $t$-equivariant projection chosen so that the composite from $A$ is the prescribed one, and let $t_*\in\Aut(\flie_3(V_s))$ extend $t|_{V_s}$ linearly. Seeking a Lie homomorphism $\Psi\colon\flie_3(I)\to\flie_3(V_s)$ of the form $w\mapsto\varpi_s(w)+\psi_2(w)+\psi_3(w)$ ($w\in I$, $\psi_j\in\Hom_\Q(I,\lie_j(V_s))$) satisfying $\Psi\circ\beta=t_*\circ\Psi$ leads in degrees $j=2,3$ to linear equations of the form $\psi_j\circ t_I - (t_*|_{\lie_j(V_s)})\circ\psi_j = R_j$. For $j=2$, $t_*$ acts on $\lie_2(V_s)=Z_s$ by $-1$, while $t_I+1$ is invertible on $I$ ($\Delta_K(-1)\ne0$). For $j=3$, $t_*$ acts on $\lie_3(V_s)=V_s\otimes_\Q Z_s$ by $-t|_{V_s}$, whose eigenvalues are $-r$ and $r^{-1}$ for the roots $r,-r^{-1}$ of $p_s$—precisely the roots of $p_{-s}(t)=p_s(t^{-1})$—which are absent from the spectrum of $t_I$ because $\gcd(\ord_{\Q[t^{\pm1}]}(I),p_{-s})=1$. Thus both Sylvester operators are invertible, providing $\Psi$. Together with $\mu_K\mapsto t$, $\exp\circ\Psi\circ\bar{\Theta}\circ\log\circ f_3\circ\iota_0$ defines a homomorphism $\pi_1(M)=P_0\rtimes\langle\mu_K\rangle\to F_3(V_s)\rtimes\langle t\rangle$ whose projection to $\Gamma_s$ equals $\phi_s$ by Lemma~\ref{lem:branch-uniqueness}, forcing $a_s=0$ by Lemma~\ref{lem:class-three}, a contradiction.

Hence $H_2(W_\infty;\Q)\to H_2(N/\gamma_3 N;\Q)$ is nonzero. Because $\pi_2(W_\infty)$ maps to zero in $H_2(N;\Q)$ by Hopf's sequence, $H_2(W_\infty;\Q)$ is not spanned by spherical classes. Finally, if $G$ admitted a finite presentation with $p$ generators and $q$ relators of deficiency $p-q\ge1$, the infinite cyclic cover $\widetilde{K}_G$ of its presentation two-complex $K_G$ would have $\pi_1(\widetilde{K}_G)=N$ and chain complex $0\to R^q\xrightarrow{\partial_2}R^p\xrightarrow{\partial_1}R\to0$ over $R=\Q[t^{\pm1}]$, with $H_0(\widetilde{K}_G;\Q)\cong R/(t-1)$ and $H_1(\widetilde{K}_G;\Q)\cong B$ both $R$-torsion. Computing $\Q(t)$-ranks gives $\operatorname{rank}_R H_2(\widetilde{K}_G;\Q)=q-p+1\le0$; since $H_2(\widetilde{K}_G;\Q)=\ker(\partial_2)\subset R^q$ is torsion-free over the domain $R$, we get $H_2(\widetilde{K}_G;\Q)=0$, so $H_2(N;\Q)=0$ by Hopf's surjection on $\widetilde{K}_G$, contradicting $H_2(W_\infty;\Q)\to H_2(N;\Q)\to H_2(N/\gamma_3 N;\Q)$ being nonzero. Thus $\defic(G)\le0$.
\end{proof}

We close this section by verifying analytically that $(4_1)_{2,1}$ and $(4_1)_{2,-1}$ satisfy the nonvanishing hypothesis $a_+a_-\ne0$ of Theorem~\ref{thm:two-branches}(b). For convenience we anticipate from Lemma~\ref{lem:cable-surgery} (proved independently in Section~\ref{sec:twisting}) that for $J=4_1$ and $m=2$, the manifolds $M_k(4_1)=E_{4_1}\cup Q$ ($k\in\Z$) satisfy $M_{\pm2}(4_1)=S^3_0((4_1)_{2,\pm1})$, have Alexander polynomial $\Delta_{4_1}(t^2)\doteq t^4-3t^2+1=(t^2-t-1)(t^2+t-1)=p_+(t)p_-(t)$, and for even $k=2r$ have fundamental group generated by $E_{4_1}$ and $Q=\langle x,y\mid x^2=y^2\rangle$ with $\lambda=xy^{-1}$ and $\mu\lambda^k=x^2$, while $M_0(4_1)$ admits an orientation-reversing homeomorphism.

\begin{proposition}\leavevmode\label{prop:fig8-class-three}
For $M_k=M_k(4_1)$ with $k\in 2\Z$, both two-branch representations $\phi_+,\phi_-\colon\pi_1(M_k)\to\Gamma_\pm$ exist, and for each sign $s\in\{+,-\}$ one has $a_s(M_k)=0$ if and only if $k=0$. In particular, $(4_1)_{2,1}$ and $(4_1)_{2,-1}$ satisfy $a_+\ne0$ and $a_-\ne0$, so Theorem~\ref{thm:two-branches}\textup{(b)} applies unconditionally to both cables.
\end{proposition}

\begin{proof}
The genus-one fibered knot $4_1$ has exterior group $\pi_1(E_{4_1})=F_2\rtimes_\psi\langle\mu\rangle$, where $F_2=\langle u,w\rangle$ is free of rank two, $\psi(u)=uw$, $\psi(w)=wuw$, and $\lambda=[u,w]$ is fixed by $\psi$ (up to reversing $\lambda$, which merely negates $k$). Indeed use the once-punctured-torus open book with one positive and one negative twist about curves meeting once~\cite[proof of Lemma~5.1 and Figure~31]{CE}. Base the two generators at the boundary, reading the oriented boundary word as $[u,w]$ up to sign. With the two ends of the crossed arc ordered so that the added loop comes last, the two twists act by $w\mapsto wu$ fixing $u$ and $u\mapsto uw$ fixing $w$. These are the elementary twists of the marked punctured torus, each preserving the boundary word exactly. Their product in this order gives the indicated action (the inverse product has the two twist signs exchanged after swapping curves and choosing their orientations). The boundary section is the meridian. Gluing $Q=\langle x,y\mid x^2=y^2\rangle$ along $\lambda=xy^{-1}$ and $\mu\lambda^k=x^2$ eliminates $y=\lambda^{-1}x$ and $\mu=x^2\lambda^{-k}$, presenting $\pi_1(M_k)$ on generators $u,w,x$ with relations
\begin{equation}\label{eq:mk-relators}
\begin{gathered}
x[u,w]x^{-1}=[u,w]^{-1},\\
(x^2[u,w]^{-k})u(x^2[u,w]^{-k})^{-1}=uw,\\
(x^2[u,w]^{-k})w(x^2[u,w]^{-k})^{-1}=wuw.
\end{gathered}
\end{equation}
Notice that for $k=2r$ even, the first relation $x\lambda x^{-1}=\lambda^{-1}$ implies $x\lambda^{-k}=\lambda^k x$, so $H_1(M_k;\Z)\cong\Z$ generated by $x$ (with $u,w\in N_{M_k}$), and Lemma~\ref{lem:branch-uniqueness} applies verbatim to $M_k$.

At $k=0$, Lemma~\ref{lem:cable-surgery}(c) gives an orientation-reversing homeomorphism $F\colon M_0\to M_0$ with $F_*(x)=y=\lambda^{-1}x$. On the cyclic $p_s$-primary summand $V_s$ of $A(M_0)$, $F_*$ acts by multiplication by a unit $\nu\in V_s^\times$, inducing an automorphism $\hat{\kappa}$ of $\Gamma_s$ acting on $H_3(\Gamma_s;\Q)=\Q[N_1]$ by $(\det\nu)^2>0$. By Lemma~\ref{lem:branch-uniqueness}, $\phi_s^0\circ F_*$ is conjugate to $\hat{\kappa}\circ\phi_s^0$, whence $-a_s(M_0)=(\det\nu)^2 a_s(M_0)$ and $a_s(M_0)=0$. By Lemma~\ref{lem:class-three}, a lift $\tilde{\phi}_s^0\colon\pi_1(M_0)\to F_3(V_s)\rtimes\langle t\rangle$ exists; conjugating in $F_3(V_s)$ (as $t-1$ is invertible on $V_s$, $Z_s$, and $\lie_3(V_s)$) normalizes $\tilde{\phi}_s^0(x)=t$ and provides $U_0,W_0'\in F_3(V_s)$ projecting to the basis $\bar{u},\bar{w}\in V_s$ and satisfying~\eqref{eq:mk-relators} at $k=0$.

Now let $k\in 2\Z$ be arbitrary and suppose $\tilde{\phi}_s\colon\pi_1(M_k)\to F_3(V_s)\rtimes\langle t\rangle$ lifts $\phi_s$ (with the same projection $u\mapsto\bar{u}$, $w\mapsto\bar{w}$ to $V_s$) and is normalized by $\tilde{\phi}_s(x)=t$. Put $U=\tilde{\phi}_s(u)$, $W'=\tilde{\phi}_s(w)$, and $\Lambda=[U,W']$. In $\flie_3(V_s)$, $\log\Lambda=z_0+\ell_3$ with $z_0=\bar{u}\wedge\bar{w}\in Z_s\setminus\{0\}$ and $\ell_3\in\lie_3(V_s)$. The first relation $t\Lambda t^{-1}=\Lambda^{-1}$ gives $t\ell_3=-\ell_3$, which forces $\ell_3=0$ because $t$ on $\lie_3(V_s)$ has characteristic polynomial $p_{-s}(t)=t^2\pm t-1$ and $p_{-s}(-1)=\pm1\ne0$. Write $\log U=\log U_0+\alpha_2+\alpha_3$ and $\log W'=\log W_0'+\beta_2+\beta_3$ with $\alpha_2,\beta_2\in Z_s$ and $\alpha_3,\beta_3\in\lie_3(V_s)$. Because $t^2=1$ on $Z_s$, comparing the $Z_s$-components of the last two relations of~\eqref{eq:mk-relators} against those at $k=0$ gives $\alpha_2=\alpha_2+\beta_2$ and $\beta_2=\alpha_2+2\beta_2$, so $\alpha_2=\beta_2=0$ and $\Lambda=[U_0,W_0']=\exp(z_0)$. In class three, $\log(\Lambda^{-k}U\Lambda^k)=\log U+k[\bar{u},z_0]$ and $\log(\Lambda^{-k}W'\Lambda^k)=\log W'+k[\bar{w},z_0]$. Putting $e_1=[\bar{u},z_0]$, $e_2=[\bar{w},z_0]$ (a basis of $\lie_3(V_s)=V_s\otimes_\Q Z_s$) and $S=t^2|_{\lie_3(V_s)}$, we have $Se_1=e_1+e_2$ and $Se_2=e_1+2e_2$. Subtracting the $k=0$ identities in the central layer $\lie_3(V_s)$ yields
\[
S(\alpha_3 + ke_1) = \alpha_3 + \beta_3,\qquad S(\beta_3 + ke_2) = \alpha_3 + 2\beta_3.
\]
Solving the first equation gives $\beta_3=(S-I)\alpha_3+kSe_1$; substituting this and $e_2=(S-I)e_1$ into the second equation gives
\[
(S^2-3S+I)\alpha_3 = -kS(2S-3I)e_1.
\]
On both $V_+$ and $V_-$, $S=t^2$ satisfies $S^2-3S+I=0$, so the left-hand side vanishes identically. Meanwhile $\det(S)=1$ and $(2S-3I)^2=4(S^2-3S+I)+5I=5I$, so $S(2S-3I)$ is invertible on $\lie_3(V_s)$ and $S(2S-3I)e_1\ne0$. Thus a lift exists if and only if $k=0$. At $k=0$ the homogeneous equations leave $\alpha_3$ free and impose $\beta_3=(S-I)\alpha_3$; by Lemma~\ref{lem:class-three}, $a_s(M_k)\ne0$ for every nonzero $k\in 2\Z$.
\end{proof}

\section{Signature defects, torus twisting, and marked zero surgery of cables}\label{sec:twisting}

\subsection{Unitary and von Neumann signature defects}\label{subsec:invariants}
Let $Y$ be a closed oriented three-manifold. For a unitary representation $\alpha\colon\pi_1(Y)\to U(d)$, let $\rho(Y,\alpha)\in\R$ denote the negative of the Atiyah--Patodi--Singer difference in~\cite[formula~(2.4)]{APS2}, with normalization fixed below. For a homomorphism $\varphi\colon\pi_1(Y)\to\Gamma$ into a countable discrete group $\Gamma$, let $\rhot(Y,\varphi)\in\R$ denote the von Neumann $\rho$-invariant of Cheeger and Gromov as developed by Cochran, Orr, and Teichner~\cite[Section~5]{COT}, where $L^2$-signatures are computed over the ring $\U\Gamma$ of operators affiliated to the group von Neumann algebra of $\Gamma$. We use the sign convention
\begin{equation}\label{eq:rho-norm}
\begin{aligned}
\rho(\partial X,\alpha)&=\sign_\alpha(X)-d\,\sign(X),\\
\rhot(\partial X,\varphi)&=\sign^{(2)}_\Gamma(X)-\sign(X)
\end{aligned}
\end{equation}
whenever $\alpha$ or $\varphi$ extends across a compact oriented topological four-manifold $X$ with $\partial X=Y$ (where signatures are taken on the induced nonsingular Hermitian forms modulo their radicals). For the topological case use~\cite[Section~2, equation~(2.3)]{ChaL} for the von Neumann defect, including arbitrary countable target groups. See also~\cite[Lemma~5.9]{COT}. For the unitary formula, stabilize in the interior by connected sum with a closed simply connected four-manifold to obtain a smooth manifold~\cite[Theorem~9.9]{FNOP}. The boundary smooth structure is unique up to diffeomorphism, and the representation extends trivially on the new summand. Both signatures add, with the extra twisted term equal to $d$ times the extra ordinary term. Thus the smooth formula gives the stated identity. Compare the disk-exterior discussion in~\cite[p.~909]{Fr}. Reversing the orientation of $Y$ negates both defects. We use three properties.
\begin{enumerate}
\item[\textup{(S1)}] If $\iota\colon\Gamma\hookrightarrow\widehat{\Gamma}$ is an injective group homomorphism, then $\rhot(Y,\iota\circ\varphi)=\rhot(Y,\varphi)$~\cite[Proposition~5.13]{COT}, \cite[Section~2]{ChaL}.
\item[\textup{(S2)}] If $H_2(\partial X;\mathcal{M})\to H_2(X;\mathcal{M})$ is surjective for a unitary or $\U\Gamma$ local coefficient system $\mathcal{M}$ on $X$, then the intersection pairing on $H_2(X;\mathcal{M})$ vanishes identically, so the corresponding twisted signature of $X$ is zero.
\item[\textup{(S3)}] Let $\TT$ be a two-torus and $z\in\pi_1(\TT)$. If $\varphi(z)\in\Gamma$ has infinite order, then $\varphi(z)-1$ is invertible in $\U\Gamma$ (by embedding $\U\langle\varphi(z)\rangle\hookrightarrow\U\Gamma$), so $H_*(\TT;\U\Gamma)=0$. Likewise, if $1$ is not an eigenvalue of $\alpha(z)\in U(d)$, then $H_*(\TT;\C^d_\alpha)=0$. Indeed the action of a torus loop minus the identity is chain null-homotopic by translating the universal cover along the loop. Its inverse commutes with the other torus operators. This contracts the complex even for a nonprimitive loop.
\end{enumerate}

\begin{lemma}\leavevmode\label{lem:circle-bundle}
Let $X_e\to T^2$ be the oriented two-disk bundle of Euler number $e\ne0$ over the two-torus, put $N_e=\partial X_e$, and let $\lambda\in\pi_1(N_e)$ denote its oriented circle fiber.
\begin{enumerate}
\item[\textup{(a)}] If $\chi\colon\pi_1(N_e)\to U(1)$ is a nontrivial character with $\chi(\lambda)=e^{2\pi i\theta}$ ($0\le\theta<1$), then $\rho(N_e,\chi)=2e\,\theta(1-\theta)-\sign(e)$.
\item[\textup{(b)}] If $\varphi\colon\pi_1(N_{\pm1})\to\Gamma$ is injective, then $\rhot(N_{\pm1},\varphi)=\mp\tfrac23$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The zero section $S\subset X_e$ satisfies $[S]^2=e$, so $\sign(X_e)=\sign(e)$. If $\theta=0$, then $\chi(\lambda)=1$, so $\chi$ factors through a nontrivial character of $\pi_1(T^2)=\pi_1(X_e)$; by~(S3), $H_2(X_e;\C_\chi)=H_2(T^2;\C_\chi)=0$, and~\eqref{eq:rho-norm} gives $\rho(N_e,\chi)=-\sign(e)$. Assume now that $0<\theta<1$, and choose lifts $u_1,u_2\in\pi_1(N_e)$ of a positively oriented basis of $\pi_1(T^2)$. In $\pi_1(N_e)$, $\lambda$ is central and $[u_1,u_2]=\lambda^e$, so $\chi(\lambda)^e=1$ and the pair $(\chi(u_1),\chi(u_2))\in U(1)^2$ may vary arbitrarily for fixed $\theta$. On this connected family of characters, $\chi(\lambda)\ne1$ forces $H_*(N_e;\C_\chi)=0$ by the circle-fiber spectral sequence. The real defect varies continuously on this constant-Betti-number stratum and is locally constant modulo integers in dimension three~\cite[proof of Theorem~2.1, pp.~93--94]{Lev}, cf.~\cite[Section~3]{APS2}. Hence it is constant. Setting $\chi(u_1)=\chi(u_2)=1$, $\chi$ has finite order $r\mid|e|$ equal to the order of $e^{2\pi i\theta}$, and $\ker(\chi)=\langle u_1,u_2,\lambda^r\rangle$. Thus the $r$-fold cyclic cover of $X_e$ associated to $\chi$ and branched along $S$ is the disk bundle $X_{e/r}$, on whose second homology the deck rotations act trivially. The Casson--Gordon formula~\cite[Lemma~2.1 and pp.~41--42]{CG} (with~\eqref{eq:rho-norm} opposite in sign to the untwisted-minus-twisted defect on~\cite[p.~42]{CG}) gives $\rho(N_e,\chi)=0-\sign(X_e)+2[S]^2\theta(1-\theta)=2e\,\theta(1-\theta)-\sign(e)$.

(b) Let $E\to\C\mathrm{P}^1$ be a rational elliptic surface ($E\cong\C\mathrm{P}^2\#9\overline{\C\mathrm{P}}^2$, $\sign(E)=-8$) given by blowing up the nine base points of a generic pencil of cubics, with twelve nodal singular fibers~\cite[pp.~10--11]{Au}, let $\nu$ be a fibered regular neighborhood of one nodal fiber, and put $E^\circ=E\setminus\bigsqcup_{j=1}^{12}\operatorname{int}(\nu_j)$. By the local Lefschetz model~\cite[pp.~10--11]{Au}, $\nu$ arises from $T^2\times D^2$ by attaching a $-1$-framed two-handle along a primitive vanishing cycle $\alpha\subset T^2\times\{1\}$, with monodromy a right-handed Dehn twist $\tau_\alpha$ around $+\partial D^2$. The attaching curve is nonseparating, so the added handle contributes no second homology and the regular fiber spans with square zero. Thus $\sign(\nu)=0$, $\sign(E^\circ)=\sign(E)=-8$, and $\partial\nu\cong N_1$ (viewed as a circle bundle with fiber $\alpha$ over $T^1\times\partial D^2$), so $\partial E^\circ=-12\,N_1$. To check the sign, take oriented coordinates $(x,y)$ with $\alpha$ the $x$-circle and write $(x,y,1)\sim(x+y,y,0)$ for the boundary bundle. Its orientation is $(x,y,t)$ with $t$ increasing around the base of the fibration. Over the oriented $(y,t)$-square, lift the boundary with $x=0$ along bottom and sides. On the top, traversed from $y=1$ to $0$, the matching section has $x=1-y$ modulo one. The obstruction winding is $+1$. Because the twelve-punctured sphere has free fundamental group, the bundle extension of $\pi_1(E^\circ)$ splits, yielding a monodromy homomorphism $\Phi\colon\pi_1(E^\circ)\to\Gamma_0:=\Z^2\rtimes\SL(2,\Z)$. Each local nodal monodromy is an infinite-order parabolic transvection, so $\Phi$ is injective on each boundary component $\pi_1(N_1)$, and by~(S3) the torus fibers—and hence $E^\circ$ itself by the Serre spectral sequence—are acyclic over $\U\Gamma_0$. Applying~\eqref{eq:rho-norm} to $(E^\circ,\Phi)$ gives $-12\,\rhot(N_1,\Phi|_{\pi_1(N_1)})=0-(-8)=8$, so $\rhot(N_1,\Phi|_{\pi_1(N_1)})=-\tfrac23$. For an arbitrary injection $\varphi\colon\pi_1(N_1)\hookrightarrow\Gamma$, both $\varphi$ and $\Phi|_{\pi_1(N_1)}$ compute $\rhot(N_1,\id_{\pi_1(N_1)})$ by~(S1). Orientation reversal $N_{-1}=-N_1$ gives $\rhot(N_{-1},\varphi)=+\tfrac23$.
\end{proof}

\begin{lemma}[torus twisting]\leavevmode\label{lem:torus-twisting}
Let $Y=Y'\cup_\TT Y''$ be a closed oriented three-manifold decomposed along an embedded torus $\TT$. Let $\lambda,s$ be a basis of $\pi_1(\TT)$ such that $[\lambda]=0$ in $H_1(Y';\Q)$ and in $H_1(Y'';\Q)$, and $[s]\ne0$ in $H_1(Y;\Q)$. For an integer $j\ne0$, let $Y_j$ be obtained by regluing $Y'$ and $Y''$ along $\TT$ so that $\lambda$ of $Y''$ is identified with $\lambda$ of $Y'$ and $s$ of $Y''$ is identified with $s\lambda^j$ of $Y'$. Then there exist $e=\pm j$ (with sign depending only on orientation conventions) and a compact oriented smooth four-manifold $Z$ with $\partial Z=Y_j\sqcup(-Y)\sqcup(-N_e)$ such that for every unitary representation $\alpha$ of $\pi_1(Z)$ of dimension $d$ satisfying $H_1(\TT;\C^d_\alpha)=0$,
\begin{equation}\label{eq:twist-change}
\rho(Y_j,\alpha)-\rho(Y,\alpha)=\rho(N_e,\alpha)+d\,\sign(e),
\end{equation}
and the same formula holds for $\rhot$ with $d=1$ whenever $\varphi\colon\pi_1(Z)\to\Gamma$ satisfies $H_1(\TT;\U\Gamma)=0$.
\end{lemma}

\begin{proof}
The circle bundle $N_e$ ($e=\pm j$) is also the torus bundle over $S^1$ with fiber $\TT$ and monodromy $\lambda\mapsto\lambda$, $s\mapsto s\lambda^j$. Form $Z$ from $(Y\times[0,1])\sqcup(N_e\times[0,1])$ by identifying a bicollar of $\TT\times\{1\}$ in $Y\times\{1\}$ with a bicollar of a fiber torus $\TT\times\{1\}$ in $N_e\times\{1\}$ so as to reverse the normal coordinate of the bicollar and round corners. Then the incoming boundary is $(-Y)\sqcup(-N_e)$, while crossing the inserted mapping torus shifts the gluing on $Y\times\{1\}$ by the monodromy, producing $Y_j$. If $H_1(\TT)=0$ in the twisted coefficient system on $Z$, then Mayer--Vietoris shows that $H_2(Y)\oplus H_2(N_e)\to H_2(Z)$ is surjective, so the twisted signature of $Z$ vanishes by~(S2). Choose the base loop $u$ of the inserted torus bundle in the direction for which $u s u^{-1}=s\lambda^j$, $u\lambda u^{-1}=\lambda$. Based on the $Y'$ side, the outgoing inclusion then fixes $\pi_1(Y')$ and conjugates $\pi_1(Y'')$ by $u$, as crossing the inserted cylinder changes the path to that side by $u$. The sign of $e/j$ is unchanged by replacing $s$ by $s\lambda^i$, a determinant-one change of basis.

By~\eqref{eq:rho-norm}, it remains to prove $\sign(Z)=-\sign(e)$. Over $\Q$, Mayer--Vietoris gives
\[
\begin{aligned}
H_2(Z;\Q)/\im H_2(Y\sqcup N_e;\Q) &\cong \ker\bigl(H_1(\TT;\Q)\to H_1(Y;\Q)\oplus H_1(N_e;\Q)\bigr)\\
&=\langle[\lambda]\rangle,
\end{aligned}
\]
since $[\lambda]=0$ in both $H_1(Y;\Q)$ and $H_1(N_e;\Q)$, whereas $[s]\ne0$. Choose rational two-chains $F'\subset Y'$, $F''\subset Y''$, and $C\subset N_e$ with boundary $\lambda$. Because $F'-F''$ is a closed cycle in $Y$, the generator of the one-dimensional quotient above is represented both by $F'\cup(-C)$ and by $F''\cup(-C')$, where $F'$ and $F''$ lie on opposite sides of $\TT$ in $Y$ and $C,C'$ lie at slightly different $[0,1]$-levels in $N_e\times(0,1]$ joined by a collar along $\lambda$. Their intersection occurs entirely in $N_e\times(0,1]$ and equals up to universal sign the rational linking number of two parallel fibers of $N_e$, which has absolute value $1/|e|\ne0$ (a section over the punctured base torus meets a fiber once and has boundary $\pm e\lambda$). Because classes from the outgoing boundary $Y_j$ lie in the radical of the intersection form on $H_2(Z;\Q)$, they cannot kill this nondegenerate one-dimensional space; hence $\sign(Z)=\pm1$ depends only on $e$. To calibrate the sign, take $Y=S^1\times S^2=(D^2\times S^1)\cup_\TT(D^2\times S^1)$ with $\lambda=\partial D^2\times\{*\}$, so that $Y_j\cong S^1\times S^2$, and take a character $\chi$ on $Z$ with $\chi(\lambda)=1$, $\chi(s)\ne1$, and $\chi$ trivial on the base circle of $N_e$. Then $H_*(\TT;\C_\chi)=0$ by~(S3), $\rho(S^1\times S^2,\chi)=0$ (extending over $S^1\times D^3$), and Lemma~\ref{lem:circle-bundle}(a) at $\theta=0$ gives $-\sign(Z)=0-0-\rho(N_e,\chi)=\sign(e)$.
\end{proof}

We apply Lemma~\ref{lem:torus-twisting} in two situations:
\begin{enumerate}
\item[\textup{(i)}] Suppose $\alpha\colon\pi_1(Z)\to U(d)$ satisfies $\alpha(\lambda)^j=I_d$, sends the base circle of $N_e$ to $I_d$, and has $1$ absent from the eigenvalues of $\alpha(\lambda)$. Then $H_*(\TT;\C^d_\alpha)=0$ by~(S3), and $\alpha(\pi_1(N_e))$ is generated by the commuting unitary matrices $\alpha(\lambda)$ and $\alpha(s)$, so $\alpha|_{\pi_1(N_e)}$ splits into nontrivial characters with $\lambda$-values $e^{2\pi i\theta_1},\dots,e^{2\pi i\theta_d}$ ($0<\theta_\nu<1$). Lemma~\ref{lem:circle-bundle}(a) and~\eqref{eq:twist-change} yield
\begin{equation}\label{eq:unitary-twist-step}
\rho(Y_j,\alpha)-\rho(Y,\alpha) = 2e\sum_{\nu=1}^d \theta_\nu(1-\theta_\nu).
\end{equation}
\item[\textup{(ii)}] Suppose $j=\pm1$ (so $e=\pm1$) and $\varphi\colon\pi_1(Z)\to\Gamma$ restricts injectively to $\pi_1(N_e)$ (so $\varphi(\lambda)$ has infinite order and $H_*(\TT;\U\Gamma)=0$ by~(S3)). Lemma~\ref{lem:circle-bundle}(b) and~\eqref{eq:twist-change} yield
\begin{equation}\label{eq:l2-twist-step}
\rhot(Y_{\pm1},\varphi)-\rhot(Y,\varphi) = -\frac{2}{3}e + e = \frac{e}{3}.
\end{equation}
\end{enumerate}

\subsection{Marked zero surgery of a cable}\label{subsec:cable-surgery}
Let $J\subset S^3$ be an oriented knot with exterior $E_J$, $\pp=\pi_1(E_J)$, positive meridian $\mu$, Seifert longitude $\lambda$, and integral Alexander module $A_{\Z}(J)=H_1(E_J;\Z[s^{\pm1}])$. For $m\ge2$, let $\Sigma$ be a round two-sphere with $m$ open disks centered equidistantly along the equator removed, permuted cyclically by a rotation of order $m$ about the polar axis, and let $Q$ be the mapping torus of this rotation. Writing $x$ and $y$ for the closed orbits of the two poles, $\pi_1(Q)=\langle x,y\mid x^m=y^m\rangle$, as is seen by cutting the orbit disk along a properly embedded arc separating the two cone points (the two fibered solid tori meet in an annulus winding $m$ times about each core). The boundary torus $\partial Q$ carries the peripheral basis $xy^{-1}$ (one equatorial boundary circle of $\Sigma$) and $x^m$ (the full $m$-fold return orbit of a boundary point). For each integer $j\in\Z$, form the closed oriented three-manifold
\[
M_j = M_j(J) := E_J \cup_{\TT} Q,\qquad \lambda = xy^{-1},\qquad \mu\lambda^j = x^m,
\]
where $\TT=\partial E_J=\partial Q$. Then $H_1(M_j;\Z)\cong\Z=\langle t\rangle$ with $x$ and $y$ mapping to $t$ and $\mu$ mapping to $t^m$.

\begin{lemma}\leavevmode\label{lem:cable-surgery}
Let $J\subset S^3$ be an oriented knot, $m\ge2$, and $\eps\in\{1,-1\}$.
\begin{enumerate}
\item[\textup{(a)}] $S^3_0(J_{m,\eps})\cong M_{\eps m}(J)$ via an orientation-preserving homeomorphism carrying a positive meridian of $J_{m,\eps}$ to $x$ in $H_1(M_{\eps m}(J);\Z)$.
\item[\textup{(b)}] For every $j\in\Z$, $H_1(M_j;\Z[t^{\pm1}])\cong A_{\Z}(J)\otimes_{\Z[s^{\pm1}]}\Z[t^{\pm1}]$ with $s=t^m$, of order $\Delta_J(t^m)$.
\item[\textup{(c)}] If $J$ is negative amphichiral, then $M_0(J)$ admits an orientation-reversing basepoint-preserving homeomorphism $F$ satisfying $F_*(\mu)=\mu$, $F_*(\lambda)=\lambda^{-1}$, $F_*(x)=y$, and $F_*(y)=x$. When $m=2$, $M_0(J)$ also admits an orientation-reversing homeomorphism $F$ satisfying $F_*(\mu)=\mu$, $F_*(\lambda)=\lambda^{-1}$, and $F_*(x)=x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In zero-framed tubular coordinates $(u,v)\in S^1\times D^2$ around $J$ (where $u$ traces $\lambda$ and $\partial D^2$ traces $\mu$), represent the pattern $J_{m,\eps}$ by $v^m=r^m u^\eps$ for fixed $0<r<1$. On the pattern complement inside $S^1\times D^2$, the circle action $(u,v)\mapsto(e^{ima}u,e^{i\eps a}v)$ advances the phase of $v^m-r^m u^\eps$ by $\eps ma$. Make $r$ a radial cutoff equal to the original constant near the pattern and zero near the outer boundary, decreasing only where $|v|>r$. This preserves equivariance and introduces no zero. Restricting to the outer torus $\partial(S^1\times D^2)$ shows that this phase map has degrees $m$ on $\mu$ and $0$ on $\lambda$, while on a small invariant tube around the pattern its degree on a positive pattern meridian is~$1$. Thus the phase map represents linking number with $J_{m,\eps}$, kills the preferred zero-framed longitude of $J_{m,\eps}$ in $S^3$ (the pattern meridian and the outer longitude generate the homology of the pattern complement and linking agrees on both), and serves as angular normal coordinate around the pattern. Zero surgery therefore caps the single pattern boundary circle of each phase fiber by a disk and extends the periodic first-return map across the cap by rotation of order $m$ around its center.

Because the phase map is primitive, the capped fiber is connected. It is an $m$-sheeted branched cover of the orbit disk, branched fully of order $m$ over the core orbit $v=0$ and the center of the surgery cap, so its Euler characteristic is $m-2(m-1)=2-m$. Since it has $m$ outer boundary circles (each a longitude $\lambda$ on $\TT$), it is a planar $m$-holed sphere $\Sigma$. One positive return, at $a=2\pi\eps/m$, permutes the $m$ holes cyclically, fixes the two branch poles, and rotates by a single step, identifying the filled tube with $Q$ (exchanging the two poles if needed) and mapping the surgery core to a pole orbit of class $t$. Following an outer boundary point through $m$ positive returns traces $\mu\lambda^{\eps m}=x^m$. Splitting a meridian arc of the sphere connecting the two poles into base paths from a point on the equator of the boundary of a hole, with the two paths exchanged by equatorial reflection, the loop $xy^{-1}$ bounds the lune between that meridian arc and its single-step rotate, which encloses one hole; ordering the poles and paths along that hole gives $xy^{-1}=\lambda$.

(b) The infinite cyclic cover of $Q$ associated to $H_1(M_j;\Z)=\langle t\rangle$ is $\Sigma\times\R$, to whose $m$ boundary cylinders the $m$ connected components of the pullback cover of $E_J$ attach. Each equatorial boundary circle of $\Sigma$ bounds a lifted Seifert surface in its attached copy of the infinite cyclic cover of $E_J$, and together these $m$ circles generate $H_1(\Sigma;\Z)$, while the bipartite incidence graph of the pieces is a star tree with no cycles. Mayer--Vietoris therefore gives $H_1(M_j;\Z[t^{\pm1}])\cong A_{\Z}(J)\otimes_{\Z[s^{\pm1}]}\Z[t^{\pm1}]$ for every $j\in\Z$.

(c) Reflection of $\Sigma$ across the equatorial plane commutes with the order-$m$ rotation, swaps the two poles, and reverses each boundary circle, inducing an orientation-reversing homeomorphism of $Q$ with $xy^{-1}\mapsto(xy^{-1})^{-1}=yx^{-1}$, $x^m\mapsto x^m$, and $x\leftrightarrow y$. When $m=2$, reflection across the axial plane passing through both poles and the centers of the two holes likewise commutes with the half-turn, reverses each hole boundary, and fixes both poles; choosing a point on the boundary in this plane and the path along the fixed meridian to the first pole yields $x\mapsto x$. This second choice can be transported to the first basepoint along the boundary, using the transported path for $x$. Equivalently, move the endpoint of the first pole path along the hole boundary to the axial plane and isotope the interior in the adjacent sector. On $E_J$, the negative amphichiral symmetry $f$ reverses both $S^3$ and $J$, so $f_*(\mu)=\mu$ and $f_*(\lambda)=\lambda^{-1}$. At $j=0$, the peripheral maps $(\lambda\mapsto\lambda^{-1},\mu\mapsto\mu)$ on $\TT$ agree up to isotopy and glue across a collar while fixing the basepoint.
\end{proof}

\section{An elementary proof for \texorpdfstring{$(4_1)_{2,\pm1}$}{(4\_1)\_\{2,+-1\}} via \texorpdfstring{$\SL(2,3)$}{SL(2,3)}}\label{sec:finite-proof}

Before proving Theorem~\ref{thm:cables-main} in full generality using von Neumann $\rho$-invariants, we give a short, purely finite-dimensional proof for $(4_1)_{2,\pm1}$ in integral homology balls using the binary tetrahedral group $\SL(2,3)\cong Q_8\rtimes(\Z/3\Z)$, where $Q_8\subset\SU(2)$ is the quaternion group of order~$8$. Put $q(t)=t^2+t+1\in\F_2[t^{\pm1}]$ and $\F_4=\F_2[t^{\pm1}]/(q)$. For an oriented knot $K\subset S^3$, write $M=S^3_0(K)$, $N_M=\ker(\pi_1(M)\twoheadrightarrow\Z=\langle t\rangle)$, and $A_{\F_2}(K)=H_1(M;\F_2[t^{\pm1}])$.

\begin{proposition}\leavevmode\label{prop:sl23-average}
Let $K\subset S^3$ be a knot for which the $q$-primary summand of $A_{\F_2}(K)$ is cyclic of the form $\F_2[t^{\pm1}]/(q^2)$. Suppose that $K$ bounds a locally flat disk in an integral homology ball. Then:
\begin{enumerate}
\item[\textup{(a)}] There exists an epimorphism $N_M\twoheadrightarrow Q_8$ on which conjugation by a positive meridian $\mu_K$ acts as an automorphism of order~$3$. For every $\tau\in U(1)$ this defines a unitary representation $\alpha_\tau\colon\pi_1(M)\to U(2)$ sending $N_M$ onto $Q_8\subset\SU(2)$ and $\mu_K$ to $\tau A$ with $A\in\SU(2)$, $A^3=I_2$. Up to conjugation in $U(2)$, $\alpha_\tau$ is unique (independently of the disk).
\item[\textup{(b)}] There exist roots of unity $\zeta_1,\dots,\zeta_r\in U(1)$ ($r\ge1$) such that
\begin{equation}\label{eq:finite-phase-sum}
\sum_{i=1}^r \rho(M,\alpha_{\zeta_i\tau}) = 0\qquad\text{for every transcendental }\tau\in U(1).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $W$ be the exterior of the disk ($c=1$, $T=t$) and let $V$ be the $q$-primary summand of the finite module $H_1(W;\F_2[t^{\pm1}])$.

\emph{Step 1: Central $2$-group extension.} By Lemma~\ref{lem:disk-duality}(a) with $k=\F_2$ and $c=1$, the kernel and image of $A_{\F_2}(K)\to H_1(W;\F_2[t^{\pm1}])$ have reciprocal orders in $\F_2[t^{\pm1}]$. Because $q$ is self-reciprocal and irreducible over $\F_2$ and the $q$-primary part of $A_{\F_2}(K)$ is $\F_2[t^{\pm1}]/(q^2)$, the projected image $I\subset V$ of $A_{\F_2}(K)$ has order $q$, so $I\cong\F_4$ has four elements (note that $I\to V$ need not admit an equivariant retraction $V\twoheadrightarrow\F_4$ when $I\subset qV$). Let $t$ act diagonally on $V\otimes_{\F_2}V$, let $C\subset V\otimes_{\F_2}V$ be the generalized $1$-eigenspace of $t$, and let $\pr\colon V\otimes_{\F_2}V\to C$ be the equivariant primary projection. On $E=V\times C$, the product $(v,a)(v',a')=(v+v',a+a'+\pr(v\otimes v'))$ defines a finite $2$-group with central subgroup $C$ and compatible $t$-action. Because $t-1$ is nilpotent on $C$, $C$ has a filtration by one-dimensional trivial $\F_2[\Z]$-modules; since $H^2(W;\F_2)=0$, we obtain $H^2(\pi_1(W);C)\hookrightarrow H^2(W;C)=0$. Thus the natural map $\pi_1(W)\to V\rtimes\Z$ lifts to $\Theta\colon\pi_1(W)\to E\rtimes\Z$.

\emph{Step 2: Quaternionic boundary image.} Put $H=\Theta(N_M)\le E$. Choose an $\F_2$-basis $u,v$ of $I\cong\F_4$; in $E$, the commutator $z_0:=[(u,0),(v,0)]=(0,\pr(u\otimes v-v\otimes u))$ satisfies $t(u\otimes v-v\otimes u)=\det(t|_I)(u\otimes v-v\otimes u)=u\otimes v-v\otimes u$ (as $q(t)=t^2+t+1$ has constant term~$1$), so $u\otimes v-v\otimes u$ already lies in $C$ and $z_0\ne0$ has order~$2$. Hence $[H,H]=\{1,z_0\}$. The abelianization $H/\langle z_0\rangle$ is a finite quotient of $H_1(M;\Z[t^{\pm1}])$, on which $t-1$ is surjective and hence bijective on every finite quotient; meanwhile $t-1$ is nilpotent on $(H\cap C)/\langle z_0\rangle$. Therefore $H\cap C=\langle z_0\rangle$, giving $|H|=|I|\cdot|\langle z_0\rangle|=8$. Conjugation by $\mu_K$ induces an order-$3$ automorphism $t|_I$ of $H/\langle z_0\rangle\cong\F_4$, so $H$ is a nonabelian group of order~$8$ admitting an automorphism of order divisible by~$3$ (whereas $\Aut(D_8)\cong D_8$ has order~$8$). Thus $H\cong Q_8$ with $z_0=-1$, and since $\Aut(Q_8)\cong S_4$ has no element of order~$6$, the induced meridian automorphism of $Q_8$ has order~$3$, realized by conjugation by a matrix $A\in\SU(2)$ with $A^3=I_2$.

\emph{Step 3: Uniqueness.} The surjection $A_{\F_2}(K)\twoheadrightarrow\F_4$ is unique up to multiplication by $\F_4^\times$ (module automorphisms) because $\F_2[t^{\pm1}]/(q^2)$ has a unique maximal submodule. If the two order-three actions differ, first identify the two irreducible $\F_2[t^{\pm1}]$-modules. Every group automorphism of $Q_8/\{\pm1\}\cong\F_2^2$ lifts to a permutation and sign change of the quaternion axes, hence to conjugation in $\SU(2)$. Thus two representations as in~(a) may be conjugated so that they induce the same map $N_M\to Q_8/\{\pm1\}$. Their order-$3$ matrices $A,A'\in\SU(2)$ then normalize $Q_8$ with the same outer action, so $A'\in Q_8 A$ (as the centralizer of $Q_8$ in $\SU(2)$ is $\{\pm I_2\}$ and $(-A)^3=-I_2$). The four elements of order~$3$ in the coset $Q_8 A$ are permuted transitively under conjugation by $Q_8/\{\pm1\}$, aligning $A'=A$. The two maps on $N_M$ then differ by a $t$-equivariant homomorphism $H_1(M;\Z[t^{\pm1}])\to\{\pm1\}$, which is trivial by surjectivity of $t-1$.

\emph{Step 4: Phase-averaged vanishing.} Let $k$ be the finite order of $t$ on $E$, and compose $\Theta$ with the reduction $E\rtimes\Z\to E\rtimes(\Z/k\Z)$, writing $\bar\Theta$ for the resulting finite representation, in which $z_0$ remains central of order~$2$. Choose an irreducible unitary representation $\beta_0$ of $E\rtimes(\Z/k\Z)$ with $\beta_0(z_0)=-I$ (present in the regular representation), realizable over a number field $F\subset\C$. For $\gamma\in\pi_1(W)$ of meridional height $|\gamma|\in\Z$, consider $z^{|\gamma|}\beta_0(\bar\Theta(\gamma))$ over the rational function field $F(z)$. Because $S^1\to W$ is an $\F_2$-homology equivalence and $\ker(\pi_1(W)\to\Z)$ acts through the finite $2$-group $E$, Proposition~4.1 of Friedl and Powell~\cite{FP} (with trivial auxiliary cover and $p=2$; compare~\cite[Theorem~3.11]{Let}) identifies the twisted homology of $W$ with that of the meridian circle. The latter vanishes since $\det(z\beta_0(\bar\Theta(\mu_K))-I_d)$ has nonzero constant term, so $H_*(W;F(z)^d)=0$. For transcendental $\tau\in U(1)$, evaluation $z\mapsto\tau$ embeds $F(z)\hookrightarrow\C$, so the unitary system $\beta_\tau(\gamma)=\tau^{|\gamma|}\beta_0(\bar\Theta(\gamma))$ satisfies $H_*(W;\C^d_{\beta_\tau})=0$. Since $H_2(W;\Q)=0$,~\eqref{eq:rho-norm} gives $\rho(M,\beta_\tau|_{\pi_1(M)})=0$. On $H=Q_8$, $\beta_0(z_0)=-I$ forces $\beta_0|_H$ to be a direct sum of $r\ge1$ copies of the unique two-dimensional irreducible representation of $Q_8$; by Schur's lemma, $\beta_\tau(\mu_K)=(\tau A)\otimes B_0$ for a unitary matrix $B_0\in U(r)$ of finite order independent of $\tau$. Diagonalizing $B_0$ with root-of-unity eigenvalues $\zeta_1,\dots,\zeta_r$ and applying uniqueness splits $\beta_\tau|_{\pi_1(M)}\cong\bigoplus_{i=1}^r\alpha_{\zeta_i\tau}$, yielding~\eqref{eq:finite-phase-sum}.
\end{proof}

\begin{proposition}\leavevmode\label{prop:fig8-finite}
Via Proposition~\ref{prop:sl23-average} alone, neither $(4_1)_{2,1}$ nor $(4_1)_{2,-1}$ bounds a locally flat disk in any integral homology ball.
\end{proposition}

\begin{proof}
Since $(4_1)_{2,-1}=-(4_1)_{2,1}$, it suffices to exclude $K=(4_1)_{2,1}$. Suppose $K$ bounds a locally flat disk in an integral homology ball. By Lemma~\ref{lem:cable-surgery}(a)--(b) with $J=4_1$ and $m=2$, $M=S^3_0(K)=M_2(4_1)$ and $A_{\F_2}(K)\cong\F_2[t^{\pm1}]/(t^4+t^2+1)=\F_2[t^{\pm1}]/(q^2)$. Let $\alpha_\tau\colon\pi_1(M)\to U(2)$ be given by Proposition~\ref{prop:sl23-average}(a). The fiber surface of $4_1$ has free fundamental group $\langle u,w\rangle$ with $\lambda=[u,w]$, and its mod-$2$ homology $\F_2[s^{\pm1}]/(s^2+s+1)$ maps isomorphically onto the unique $\F_4$-quotient of $A_{\F_2}(K)$ under $s=t^2$. Thus $\alpha_\tau(u),\alpha_\tau(w)$ project to a basis of $Q_8/\{\pm I_2\}$, so they generate $Q_8$ and $\alpha_\tau(\lambda)=[\alpha_\tau(u),\alpha_\tau(w)]=-I_2$.

Because $\alpha_\tau(\lambda)^2=I_2$, the restrictions of $\alpha_\tau$ to $E_{4_1}$ and $Q$ glue consistently across $\mu=x^2$ to define a representation $\alpha_\tau^0\colon\pi_1(M_0(4_1))\to U(2)$. Applying Lemma~\ref{lem:torus-twisting} and~\eqref{eq:unitary-twist-step} with $Y=M_0(4_1)$, $s=\mu$, $j=2$ ($e=\pm2$), base circle mapped to $I_2$, and $\theta_1=\theta_2=\tfrac12$ (from $\alpha_\tau(\lambda)=-I_2$) gives
\[
\rho(M,\alpha_\tau)-\rho(M_0(4_1),\alpha_\tau^0) = 2e\Bigl(\frac{1}{4}+\frac{1}{4}\Bigr) = e = \pm2.
\]
Let $F\colon M_0(4_1)\to M_0(4_1)$ be the orientation-reversing homeomorphism of Lemma~\ref{lem:cable-surgery}(c) satisfying $F_*(x)=x$. In $\pi_1(M_0(4_1))$, $x$ projects to the generator $t$ of $H_1(M_0(4_1);\Z)$, so $\alpha_\tau^0(x)=\tau A'$ with $A'\in Q_8 A$ satisfying $(A')^3=\pm I_2$. Writing $\tau A'=\tilde{\tau}\tilde{A}$ with $(\tilde{\tau},\tilde{A})$ equal to $(\tau,A')$ if $(A')^3=I_2$ and to $(-\tau,-A')$ if $(A')^3=-I_2$, we have $\tilde{A}^3=I_2$, and because $F_*(x)=x$, both $\alpha_\tau^0$ and $\alpha_\tau^0\circ F_*$ assign the same scalar phase $\tilde{\tau}$ to $x$. Step~3 of Proposition~\ref{prop:sl23-average} applied to $(M_0(4_1),x)$ therefore shows that $\alpha_\tau^0\circ F_*$ is conjugate in $U(2)$ to $\alpha_\tau^0$. Since $F$ reverses orientation, $\rho(M_0(4_1),\alpha_\tau^0)=-\rho(M_0(4_1),\alpha_\tau^0)=0$, whence $\rho(M,\alpha_\tau)=e=\pm2$ with the same sign for every $\tau\in U(1)$, contradicting~\eqref{eq:finite-phase-sum}.
\end{proof}

\begin{remark}\leavevmode\label{rem:finite-scope}
The argument of Proposition~\ref{prop:fig8-finite} also works for a negative amphichiral $J$ if $s^2+s+1$ divides $\Delta_J(s)\bmod 2$ exactly once. Indeed the simple primary block becomes $\F_2[t^{\pm1}]/(q^2)$ under $s=t^2$, by Lemma~\ref{lem:cable-surgery}(b). The quotient modulo $q$ restricts to an isomorphism on the companion's simple block, since adjoining $t$ with $s=t^2$ induces Frobenius on the residue field. The commutator pairing on $Q_8/\{\pm1\}$ is the nonzero alternating form. Over $\F_4$ its value on the surface bivector is nonzero by the determinant-derivative calculation of Subsection~\ref{subsec:longitude}, valid in characteristic two for the distinct reciprocal roots of $q$. Thus the longitude again maps to $-I_2$. The remaining phase and symmetry arguments are unchanged. For $8_3$ the reduction $4s^2-9s+4\equiv s$ is a unit, so this approach misses that example.
\end{remark}

\section{General negative amphichiral cables and linear independence}\label{sec:cables-proofs}

\subsection{Eigenvalue parity and pairing at powers of two}\label{subsec:eigenvalues}
We now prove Theorem~\ref{thm:cables-main}. Fix $K=J_{m,\eps}$ with $m\ge2$ and $\eps\in\{1,-1\}$, put $k=\eps m$, and write $M=S^3_0(K)=M_k(J)$ by Lemma~\ref{lem:cable-surgery}(a). Suppose toward a contradiction that $K$ bounds a locally flat disk $D$ in a $\Z/2$-homology ball $X$, with exterior $W$, odd meridian index $c>0$ (so $\epsilon_W(\mu_K)=T^c=t$), and $R=\Q[T^{\pm1}]$. Applying Lemma~\ref{lem:disk-duality}(a) over the field $\Q$, write $A_T=H_1(M;R)$ (which is isomorphic to $H_1(M;\Q[t^{\pm1}])\otimes_{\Q[t^{\pm1}]}R$) and $B=H_1(W;R)$. Let $V$ be the $g(T^{cm})$-primary summand of $B$, and let $I\subset V$ be the image of $A_T$ in $V$.

By Lemma~\ref{lem:cable-surgery}(b), the $g(T^{cm})$-primary summand of $A_T$ is isomorphic to the quotient $\Q[T^{\pm1}]/(g(T^{cm}))$, which is squarefree over $\Q$ because $g\in\Q[s^{\pm1}]$ is irreducible and $g(0)\ne0$. Let $\mathcal{S}\subset\C^\times$ denote the set of eigenvalues of $T$ on $I\otimes_\Q\C$. If $l\in\C^\times$ is any root of $g(T^{cm})$ with minimal polynomial $h\in\Q[T]$ and $\bar{h}(T)=h(T^{-1})$, then $\bar{h}\not\doteq h$: otherwise, by~\eqref{eq:reciprocal-orders}, $h$ would divide $\ord_R(I)\overline{\ord_R(I)}$ (and hence $\ord_R(A_T)$) to even multiplicity, whereas any irreducible factor of $\Delta_J$ vanishing at $l^{cm}$ is associate to $g$, which has multiplicity one in $\Delta_J$. Consequently, $|l|\ne1$ (since $|l|=1$ implies $l^{-1}=\bar{l}$ is also a root of $h$, forcing $\bar{h}\doteq h$), and by~\eqref{eq:reciprocal-orders}
\begin{equation}\label{eq:half-roots}
\text{for every root }l\text{ of }g(T^{cm}),\quad\text{exactly one of }l,\,l^{-1}\text{ belongs to }\mathcal{S}.
\end{equation}

We claim first that if $\mathcal{S}'$ is any $\mathrm{Gal}(\overline{\Q}/\Q)$-invariant set of roots of $g(T^d)$ ($d\ge1$) containing exactly one of $l,l^{-1}$ for every root $l$ of $g(T^d)$, then $d$ is even. Indeed, for each root $r$ of $g$, the count $n(r)=|\{l\in\mathcal{S}':l^d=r\}|$ is independent of $r$ by irreducibility of $g$ over $\Q$; on the other hand, inversion $l\mapsto l^{-1}$ gives $n(r^{-1})=d-n(r)$, and $r^{-1}$ is also a root of $g$ because $g(s^{-1})\doteq g(s)$, forcing $2n(r)=d$.

Applying this parity observation to $\mathcal{S}$ with $d=cm$ forces $cm$ to be even; since $c$ is odd, $m$ must be even. For odd $m$ this is already a contradiction, proving Theorem~\ref{thm:cables-main} when $m$ is odd (indeed, taking $c=1$ shows that for odd $m$, $\Delta_J(t^m)$ admits no Fox--Milnor factorization $f(t)f(t^{-1})$).

Write $m=2^a m'$ with $a\ge1$ and $m'$ odd. We claim next that there exist $l,l'\in\mathcal{S}$ with $l\ne l'$ such that
\begin{equation}\label{eq:2power-pair}
\zeta := ll'\quad\text{is a root of unity of exact order }2^b,\qquad 1\le b\le a.
\end{equation}
If instead $\zeta\mathcal{S}=\mathcal{S}$ for every $2^a$-th root of unity $\zeta$, then $\mathcal{S}$ would be the full preimage under $l\mapsto l^{2^a}$ of $\mathcal{S}':=\{l^{2^a}:l\in\mathcal{S}\}$, a $\mathrm{Gal}(\overline{\Q}/\Q)$-invariant subset of the roots of $g(T^{cm'})$ inheriting~\eqref{eq:half-roots}. By the parity observation, $cm'$ would have to be even, contradicting that both $c$ and $m'$ are odd. Thus there exist $\zeta$ with $\zeta^{2^a}=1$ and $l\in\mathcal{S}$ such that $\zeta^{-1}l\notin\mathcal{S}$. Since $(\zeta^{-1}l)^{cm}=l^{cm}$ is a root of $g$,~\eqref{eq:half-roots} gives $l':=\zeta l^{-1}\in\mathcal{S}$, so $ll'=\zeta\ne1$ (as $l\in\mathcal{S}\implies l^{-1}\notin\mathcal{S}$) has order $2^b$ with $1\le b\le a$. Moreover $l'\ne l$, because $l'=l$ would imply $|l|^2=|ll'|=1$, whereas $\mathcal{S}$ contains no root of modulus~$1$.

\subsection{PTFA central extension over mod-two homology balls}\label{subsec:ptfa-lift}
Let $\Phi=\Phi_{2^b}\in\Q[T]$ be the cyclotomic polynomial of order $2^b$ ($1\le b\le a$), let $C\subset\Lambda^2_\Q V$ be the primary subspace on which $\Phi(T)$ acts nilpotently, and let $\pr\colon\Lambda^2_\Q V\to C$ be the $T$-equivariant primary projection. Form $E=V\times C$ with $(v,w)(v',w')=(v+v',w+w'+\tfrac12\pr(v\wedge v'))$, and put $\Gamma=E\rtimes\langle T\rangle$, which is PTFA. Because $W\to S^1$ (given by $T$) is an $\F_2$-homology equivalence, its pullback $W_{2^b}\to S^1$ to $2^b$-fold cyclic covers is also an $\F_2$-homology equivalence (by the $2^b$-step trivial filtration of $\F_2[\Z/2^b\Z]$). Hence $W_{2^b}$ is an $\F_2$-homology circle and therefore a rational homology circle, forcing $H_*(W;\Q[T^{\pm1}]/(\Phi))=0$ because $\Phi(T)$ divides $(T^{2^b}-1)/(T-1)$ cleanly in $\Q[T]$. This cyclotomic system is self-dual by the field trace paired with inversion of the root of unity. Since $C$ has a finite filtration with quotients isomorphic to $\Q[T^{\pm1}]/(\Phi)$, we obtain $H^2(\pi_1(W);C)\hookrightarrow H^2(W;C)=0$. Thus $\pi_1(W)\to V\rtimes\langle T\rangle$ lifts to $\Phi_W\colon\pi_1(W)\to\Gamma$. Putting $\varphi=\Phi_W|_{\pi_1(M)}$, Theorem~2.1 of~\cite{CHL} (compare~\cite[Theorem~4.2]{COT}) gives
\begin{equation}\label{eq:cable-vanishing}
\rhot(M,\varphi)=0.
\end{equation}
Notice that $t-1=T^c-1$ is invertible on $V$ (if $l^c=1$ for an eigenvalue $l$ of $T$ on $V$, then $g(1)=g(l^{cm})=0$, contradicting $\Delta_J(1)=1$) and on $C$ (the eigenvalues of $T$ on $C$ have order $2^b>1$, and $c$ is odd). Conjugating $\varphi$ in $E$ we may therefore assume $\varphi(x)=t$.

\subsection{Nonvanishing of the companion longitude}\label{subsec:longitude}
Put $C(I)=\pr(\Lambda^2_\Q I)=C\cap\Lambda^2_\Q I$ (as $I$ is $T$-semisimple). We claim that $h:=\varphi(\lambda)\in C(I)$ is nonzero and fixed by $t^m$. Choose a connected Seifert surface $R_J\subset E_J$ for $J$ with symplectic basis $a_1,b_1,\dots,a_{g_J},b_{g_J}$, so $\lambda=\prod_{\nu=1}^{g_J}[a_\nu,b_\nu]$ in $\pp$. Then $h=\sum_{\nu=1}^{g_J}\pr(\bar{a}_\nu\wedge\bar{b}_\nu)\in C(I)$, where $\bar{a}_\nu,\bar{b}_\nu\in I$ are the images of $a_\nu,b_\nu$. Over $\C$, $C(I)\otimes_\Q\C$ is spanned by lines $e_{l_1}\wedge e_{l_2}$ with $l_1,l_2\in\mathcal{S}$ and $l_1l_2$ of order $2^b$; since $2^b\mid 2^a\mid m$, $t^m=T^{cm}$ acts as the identity on $C(I)$.

Let $\xi,\xi'\colon I\otimes_\Q\C\to\C$ be the eigenline coordinate functionals of the pair $l,l'\in\mathcal{S}$ from~\eqref{eq:2power-pair}. Their restrictions to $A_\Q(J)=H_1(E_J;\Q[s^{\pm1}])$ are nonzero because $A_\Q(J)\otimes 1$ generates $A_T$ over $R$, and they define $s$-eigenvectors ($s=t^m=T^{cm}$) in $H^1(\widetilde{E}_J;\C)$ with reciprocal eigenvalues $r:=l^{cm}$ and $(l')^{cm}=\zeta^{cm}l^{-cm}=r^{-1}$. The $e_l\wedge e_{l'}$ coordinate of $h$ is $\sum_{\nu=1}^{g_J}(\xi(a_\nu)\xi'(b_\nu)-\xi(b_\nu)\xi'(a_\nu))$. Geometrically, because $\partial\widetilde{E}_J\cong S^1\times\R$ is connected and its circle factor $\lambda$ bounds a lifted Seifert surface $\widetilde{R}_J$, $H^1(\widetilde{E}_J,\partial\widetilde{E}_J;\C)\to H^1(\widetilde{E}_J;\C)$ is an isomorphism, and evaluating the relative cup product on $[\widetilde{R}_J,\partial\widetilde{R}_J]$ shows nonvanishing by Milnor's relative duality pairing~\cite[Assertion~9 and Section~5, p.~127]{Mil}.

To verify nonvanishing directly without appealing to~\cite{Mil}, let $D$ be the Seifert matrix of $R_J$ and $B_0=D-D^{\mathsf{T}}$ the skew-symmetric intersection matrix ($\det B_0=1$). In dual bases of $H_1(S^3\setminus R_J)$ and $H_1(R_J)$ for which the two push-off matrices are $D$ and $D^{\mathsf{T}}$ and the Alexander presentation is $D-sD^{\mathsf{T}}$, $\xi$ and $\xi'$ correspond to nonzero left null vectors $u^{\mathsf{T}}$ and $v^{\mathsf{T}}$ of $D-rD^{\mathsf{T}}$ and $D-r^{-1}D^{\mathsf{T}}$ respectively. Transposing $v^{\mathsf{T}}(D-r^{-1}D^{\mathsf{T}})=0$ gives $(D-rD^{\mathsf{T}})v=0$, so $v$ is a right null vector at $r$. Because $g$ has multiplicity one in $\Delta_J$, $r$ is a simple root of $\det(D-sD^{\mathsf{T}})$; differentiating the determinant via the adjugate identity $\operatorname{adj}(D-rD^{\mathsf{T}})=\kappa_0 v u^{\mathsf{T}}$ ($\kappa_0\ne0$) yields $-\kappa_0 u^{\mathsf{T}}D^{\mathsf{T}}v=\frac{d}{ds}\big|_{s=r}\det(D-sD^{\mathsf{T}})\ne0$, so $u^{\mathsf{T}}D^{\mathsf{T}}v\ne0$. Pulling back to $H^1(R_J;\C)$ gives up to nonzero push-off scalars $u^{\mathsf{T}}D^{\mathsf{T}}=(r-1)^{-1}u^{\mathsf{T}}B_0$ (using $u^{\mathsf{T}}D=r u^{\mathsf{T}}D^{\mathsf{T}}$) and $v^{\mathsf{T}}D^{\mathsf{T}}=(r^{-1}-1)^{-1}v^{\mathsf{T}}B_0$. Contracting with $B_0^{-1}$ gives the symplectic sum as a nonzero multiple of $u^{\mathsf{T}}B_0 B_0^{-1}B_0^{\mathsf{T}}v=-u^{\mathsf{T}}B_0 v=-(r-1)u^{\mathsf{T}}D^{\mathsf{T}}v\ne0$ (as $r\ne1$). Thus the $e_l\wedge e_{l'}$ coordinate of $h$ is nonzero regardless of any other pairs in $\mathcal{S}$, proving $h\ne0$.

\subsection{HNN twisting and completion of Proof of Theorem~\ref{thm:cables-main} and Corollary~\ref{cor:miyazaki}}\label{subsec:hnn-twisting}
Put $H_0=E\rtimes\langle t^m\rangle\le\Gamma$. It contains $\varphi(\pp)$, and $h\in C(I)\setminus\{0\}$ is central in $H_0$. Let $\eta\in\Aut(H_0)$ act as the identity on $E$ and send $t^m\mapsto t^m h$. Because $\varphi(\mu)=\varphi(x^m\lambda^{-k})=t^m h^{-k}$, for every $i\in\Z$ the prescriptions $\varphi_i|_{\pi_1(Q)}=\varphi|_{\pi_1(Q)}$ and $\varphi_i|_{\pp}=\eta^{k-i}\circ\varphi|_{\pp}$ satisfy $\varphi_i(\mu\lambda^i)=t^m=\varphi_i(x^m)$ and therefore define a homomorphism $\varphi_i\colon\pi_1(M_i)\to\Gamma$, with $\varphi_k=\varphi$.

For each $i\in\Z$, apply Lemma~\ref{lem:torus-twisting} to $Y=M_i=E_J\cup_\TT Q$ with $s=\mu\lambda^i$ and $j=1$, so $Y_1=M_{i+1}$ and $e=\delta\in\{1,-1\}$ is independent of $i$ because the shear from $(\lambda,\mu)$ to $(\lambda,s)$ preserves orientation. Form the HNN extension $\widehat{\Gamma}=\langle\Gamma,u\mid u\gamma u^{-1}=\eta(\gamma)\ (\gamma\in H_0)\rangle$. The base group embeds by the HNN normal form theorem. Defining $\pi_1(Z)\to\widehat{\Gamma}$ by $\varphi_i$ on $M_i$ and by $\lambda\mapsto h$, $s\mapsto t^m$, base circle $\mapsto u$ on $\pi_1(N_\delta)$ induces on $M_{i+1}$ the map agreeing with $\varphi_i$ on $\pp$ and $u\varphi_i u^{-1}$ on $\pi_1(Q)$; conjugating globally by $u^{-1}$ gives $\eta^{-1}\circ\varphi_i=\varphi_{i+1}$ on $\pp$ and $\varphi_i=\varphi_{i+1}$ on $\pi_1(Q)$, i.e., $\varphi_{i+1}$ on $M_{i+1}$. Because $h\in C$ is torsion-free and nonzero, $\langle h,t^m\rangle\cong\Z^2$ is $\eta$-invariant with $[u,t^m]=h$, and the HNN stable-letter exponent separates $u$ from $\Gamma$, the restriction to $\pi_1(N_\delta)$ is injective. By~(S1) and~\eqref{eq:l2-twist-step}, $\rhot(M_{i+1},\varphi_{i+1})-\rhot(M_i,\varphi_i)=\delta/3$ for every $i\in\Z$.

At $i=0$, we verify $\rhot(M_0,\varphi_0)=0$. First, $\varphi_0$ maps $N_{M_0}=\ker(\pi_1(M_0)\to\Z)$ into $I\times C(I)$: its $V$-coordinate lies in $I$ because $\varphi_0=\varphi$ on $[\pp,\pp]$ and the $t$-translates of $A_\Q(J)$ generate $A_\Q(M_0)$ by the star decomposition, so modulo $C(I)$ its $C$-coordinate induces a $t$-equivariant homomorphism $A_\Q(M_0)\to C/C(I)$, which vanishes because $t^m-1=s-1$ is invertible on $A_\Q(M_0)$ and nilpotent on $C$ (as $\Phi_{2^b}(T)\mid T^{2^b}-1\mid T^{cm}-1=t^m-1$). The same spectrum disjointness kills every $t$-equivariant map $A_\Q(M_0)\to C(I)$, and since $t-1$ is invertible on $C(I)$, inflation-restriction gives $H^1(M_0;C(I))=0$. Let $F\colon M_0\to M_0$ be the orientation-reversing homeomorphism of Lemma~\ref{lem:cable-surgery}(c) with $F_*(x)=y=\lambda^{-1}x$. Because $F_*$ is $\Q[t^{\pm1}]$-linear on $A_\Q(M_0)$, it acts on the cyclic $g(t^m)$-primary block by multiplication by a polynomial $\nu(t)$, and hence on $\Q[T^{\pm1}]/(g(T^{cm}))$ by $\nu(T^c)$, preserving $\ker(\Q[T^{\pm1}]/(g(T^{cm}))\twoheadrightarrow I)$ and inducing an automorphism $\kappa=\nu(T^c)$ of $I$ commuting with $T$. Thus $(\kappa,\Lambda^2\kappa|_{C(I)},\id_{\langle T\rangle})$ defines an automorphism $\hat{\kappa}$ of $\Gamma_I:=(I\times C(I))\rtimes\langle T\rangle\le\Gamma$. Both $\varphi_0\circ F_*$ and $\hat{\kappa}\circ\varphi_0$ take values in $\Gamma_I$ and induce the same quotient map to $I\rtimes\langle T\rangle$ (since $\lambda\in[\pp,\pp]$ projects to $0\in I$, so $F_*(x)=\lambda^{-1}x$ projects to $t$ in $I\rtimes\langle T\rangle$); because $H^1(M_0;C(I))=0$, they are conjugate in $\Gamma_I$. By~(S1) and orientation reversal, $\rhot(M_0,\varphi_0)=\rhot(M_0,\hat{\kappa}\circ\varphi_0)=\rhot(M_0,\varphi_0\circ F_*)=-\rhot(M_0,\varphi_0)$, so $\rhot(M_0,\varphi_0)=0$.

Summing from $i=0$ to $i=k=\eps m$ yields $\rhot(M,\varphi)=k\delta/3=\pm m/3\ne0$, contradicting~\eqref{eq:cable-vanishing}. This proves Theorem~\ref{thm:cables-main}. For Corollary~\ref{cor:miyazaki}, because $J$ is nontrivial and fibered, $\mathrm{breadth}(\Delta_J)=2g(J)>0$; thus $g=\Delta_J$ is nonconstant, irreducible over $\Q$, and satisfies $g(s^{-1})\doteq g(s)$, so Theorem~\ref{thm:cables-main} applies for every $m=2n\ge2$, and part~(a) follows for $4_1$. The strong rational sliceness in part~(b) is proved in Proposition~\ref{prop:rational-ball-sharpness}. \qed

\subsection{Linear independence for winding two: Proof of Theorem~\ref{thm:infinite-order}}\label{subsec:sums-proof}
By Hartley~\cite[Theorem~3.1(i), p.~107]{Ha}, every negative amphichiral knot $J$ satisfies $\Delta_J(t^2)\doteq f(t)f(t^{-1})$ for some $f\in\Z[t^{\pm1}]$ with $f(-t^{-1})\doteq f(t)$. Let $g\mid\Delta_J$ be as in Theorem~\ref{thm:cables-main}, and choose an irreducible factor $p_+\in\Q[t^{\pm1}]$ of $g(t^2)$ dividing $f(t)$ (replacing $p_+(t)$ by $p_+(t^{-1})$ if it divided $f(t^{-1})$ instead). Because $g$ has multiplicity one in $\Delta_J$ and $g(t^2)$ is squarefree, $p_+^2\nmid\Delta_J(t^2)$. Since $f(-t^{-1})\doteq f(t)$, we have $f(t^{-1})\doteq f(-t)$; if either $p_+(-t)$ or $p_-(t):=p_+(t^{-1})$ were associate to $p_+(t)$, then $p_+$ would divide both $f(t)$ and $f(t^{-1})$, forcing $p_+^2\mid\Delta_J(t^2)$, a contradiction. Every irreducible divisor of $g(t^2)$ has breadth at least that of $g$, since the field generated by any root contains the field generated by its square. Thus the distinct reciprocal divisors $p_+$ and $p_-$ exhaust $g(t^2)$ up to a unit. Substitution $t\mapsto-t$ must exchange them. Consequently $p_+(-t^{-1})\doteq p_+(t)$ and $p_-(t)\doteq p_+(-t)$.

Thus $K=J_{2,\eps}$ ($\Delta_K(t)\doteq\Delta_J(t^2)$) satisfies the two-branch hypothesis~\eqref{eq:two-branch-hyp} of Theorem~\ref{thm:two-branches}(a). Put $r_\pm(K):=\rhot(S^3_0(K),\phi_\pm)$. Subsections~\ref{subsec:longitude} and~\ref{subsec:hnn-twisting} did not use a slice disk to compute $\rhot$; specializing them to $m=2$, $c=1$, $T=t$, $V=I=V_\pm$, $C=Z_\pm$, and a root pair $l,l'=-l^{-1}$ of $p_\pm$ with $ll'=-1$ gives
\begin{equation}\label{eq:two-thirds}
r_+(J_{2,\eps})=r_-(J_{2,\eps})=\frac{2\eps\delta}{3},\qquad \delta\in\{1,-1\}.
\end{equation}
Here $\delta$ is fixed by the oriented gluing for this companion. In either simple module the lift exists by Lemma~\ref{lem:branch-uniqueness}. Its longitude is nonzero by the same simple-root calculation, and the sign in Lemma~\ref{lem:torus-twisting} is independent of the representation.

Suppose now that a nontrivial linear combination $\sum_{i=1}^q a_i[(J_i)_{2,1}]=0$ holds in $\Ctop$ (or more generally bounds a locally flat disk in an integral homology ball $X$). Canceling opposite pairs and using $-[(J_i)_{2,1}]=[(J_i)_{2,-1}]$, represent the left-hand side by a connected sum $L=L_1\#\dots\#L_r$ with each $L_\nu\in\{(J_i)_{2,1},(J_i)_{2,-1}\}$ such that no pair $(J_i)_{2,1},(J_i)_{2,-1}$ both occur. Taking the concordance inverse (and reversing the ambient orientation) and relabeling if necessary so that $K_1:=(J_1)_{2,1}$ occurs $a_1>0$ times and $(J_1)_{2,-1}$ does not occur, let $W$ be the exterior of a locally flat disk for $L$ in $X$ ($c=1$, $T=t$). Factor $g_1(t^2)\doteq p_+(t)p_-(t)$ as above. Because $\Delta_{J_i}(t^2)$ is a polynomial in $t^2$, if $p_+$ or $p_-$ divides $\Delta_{J_i}(t^2)$, then both $p_+(t)$ and $p_+(-t)\doteq p_-(t)$ divide it, so $g_1(t^2)\mid\Delta_{J_i}(t^2)$ and hence $g_1\mid\Delta_{J_i}$, which by hypothesis implies $i=1$. Consequently, in $A(L)=\bigoplus_{\nu=1}^r A(L_\nu)$, the $p_+$-primary part is $\bigoplus_{j=1}^{a_1}\Q[t^{\pm1}]/(p_+)$ supported solely on the $a_1$ copies of $K_1$, and likewise for $p_-$. By~\eqref{eq:reciprocal-orders}, $\ker(A(L)\to H_1(W;\Q[t^{\pm1}]))$ cannot contain both the $p_+$-primary and $p_-$-primary summands (otherwise $p_+p_-$ would divide $\ker$ to multiplicity $a_1$ and $\im$ to multiplicity $0$). Exchanging $p_+$ and $p_-$ if necessary, we obtain a nonzero map from $A(L)$ into the $p_+$-primary summand $V$ of $H_1(W;\Q[t^{\pm1}])$.

Let $C\subset\Lambda^2_\Q V$ be the primary part on which $t+1$ is nilpotent, and put $\Gamma=(V\times C)\rtimes\langle t\rangle$. Exactly as in Subsection~\ref{subsec:ptfa-lift} (with $b=1$), $\pi_1(W)\to V\rtimes\langle t\rangle$ lifts to $\Psi\colon\pi_1(W)\to\Gamma$ with $\rhot(S^3_0(L),\Psi|_{\pi_1(S^3_0(L))})=0$, normalized so that the common meridian $\mu_L$ of the connected summands maps to $t$. For each summand $L_\nu$, its preferred longitude $\lambda_\nu\in\pi_1(S^3\setminus L_\nu)$ is a product of commutators in $\ker(\pi_1\to\Z)$, so $\Psi(\lambda_\nu)\in C$, and $\lambda_\nu$ commutes with $\mu_L$; since $\mu_L$ acts on $C$ by $t$ and $t-1$ is invertible on $C$, $\Psi(\lambda_\nu)=1$. Build $X_\#$ by successive binary sums (the cylinder for $r=1$). For each pair identify the surgery solid tori in the outgoing ends of two cylinders by an orientation reversal matching meridians and reversing longitude. The remaining exteriors give zero surgery on the sum, as the two meridians agree and the product of the longitudes is killed. By van Kampen this amalgamates the two surgery groups along the meridian. Iterating,  we have $\partial X_\#=S^3_0(L)\sqcup\bigsqcup_{\nu=1}^r(-S^3_0(L_\nu))$ and $\pi_1(S^3_0(L))\twoheadrightarrow\pi_1(X_\#)$ with kernel normally generated by the $\lambda_\nu$, so $\Psi$ extends over $X_\#$ to restrictions $\Psi_\nu$ on $S^3_0(L_\nu)$. Ordinarily the core of each overlap maps injectively on $H_1$ into the two pieces, so second homology is generated from the incoming boundary at each step. Because the glued solid tori are homotopy circles mapping to $t\ne1$ in $\Gamma$ (infinite order), Mayer--Vietoris and~(S2)--(S3) give $\sign(X_\#)=\sign^{(2)}_\Gamma(X_\#)=0$, so $\sum_{\nu=1}^r\rhot(S^3_0(L_\nu),\Psi_\nu)=0$.

If $A(L_\nu)\to V$ is zero (which holds for every $\nu$ with $L_\nu\ne K_1$), then $\Psi_\nu$ maps $\ker(\pi_1(S^3_0(L_\nu))\to\Z)$ $t$-equivariantly into $C$ via $A(L_\nu)$; since $t+1$ is invertible on $A(L_\nu)$ and nilpotent on $C$, that restriction is trivial, so $\Psi_\nu$ factors through $\langle t\rangle\cong\Z$. By~\cite[Proposition~2.2(4)]{CHL}, $\rhot(S^3_0(L_\nu),\Psi_\nu)$ is the integral mean over $\omega\in U(1)$ of the Levine--Tristram signature $\sigma_{L_\nu}(\omega)$; by Litherland's satellite formula~\cite[Theorem~2]{Li} at roots of unity, extended by density and local constancy off the finitely many singular points, $\sigma_{(J_i)_{2,\pm1}}(\omega)=\sigma_{J_i}(\omega^2)+\sigma_{T_{2,\pm1}}(\omega)=0+0=0$ away from finitely many points (since $J_i$ is amphichiral and $T_{2,\pm1}$ is the unknot), so $\rhot(S^3_0(L_\nu),\Psi_\nu)=0$. Conversely, if $A(L_\nu)\to V$ is nonzero, then $L_\nu=K_1$, its image in $V$ is a copy $I_\nu\cong V_+$, $\ker(\pi_1(S^3_0(K_1))\to\Z)$ maps into $I_\nu\times(C\cap\Lambda^2_\Q I_\nu)\cong V_+\times Z_+$ (as $t+1$ is invertible on $A(K_1)$ and nilpotent on $C$), and Lemma~\ref{lem:branch-uniqueness} plus~(S1) identify $\rhot(S^3_0(L_\nu),\Psi_\nu)=r_+(K_1)$. Since at least one copy of $K_1$ has nonzero image in $V$ and all such copies contribute the same nonzero number $r_+(K_1)=\pm\tfrac23$, their sum cannot vanish, a contradiction.

Finally, for the negative amphichiral two-bridge knots $C(2a,2a)$ ($a\ge1$), the polynomial $g_a(s)=a^2s^2-(2a^2+1)s+a^2$ has discriminant $(2a^2+1)^2-4a^4=4a^2+1$, which satisfies $(2a)^2<4a^2+1<(2a+1)^2$ and is never a square, so each $g_a$ is irreducible over $\Q$; the middle-to-leading coefficient ratios $-(2+a^{-2})$ are strictly increasing in $a\ge1$, so the $g_a$ are pairwise non-associate in $\Q[s^{\pm1}]$. This completes the proof of Theorem~\ref{thm:infinite-order}. \qed

\section{Sharpness, limitations, and verification}\label{sec:verification}

\subsection{Rational homology balls with two-torsion and sharpness of bounds}\label{subsec:sharpness}
Both the $\Z/2$-homology-ball hypothesis in Theorem~\ref{thm:cables-main} and the breadth threshold $2g\ge4$ in Theorem~\ref{thm:rank-gradient} are sharp. We exhibit both sharpness phenomena simultaneously on a single smooth rational homology ball for $4_1$ and $(4_1)_{2,1}$.

\begin{proposition}\leavevmode\label{prop:rational-ball-sharpness}
There exists a compact connected oriented smooth rational homology four-ball $X_P$ with $\partial X_P=S^3$ and $H_1(X_P;\Z)\cong H_2(X_P;\Z)\cong\Z/2\Z$ such that:
\begin{enumerate}
\item[\textup{(a)}] The figure-eight knot $4_1$ (breadth $2g=2$, $g=1$) bounds a smooth proper disk $D_0\subset X_P$ whose exterior $W_0$ has solvable, elementary amenable fundamental group $\pi_1(W_0)\cong\Z^2\rtimes_B\Z$, where $B=\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$ (and in the standard four-ball $B^4$, the stevedore knot $6_1$ of breadth $2g=2$ bounds a smooth ribbon disk with solvable, elementary amenable exterior group $\mathrm{BS}(1,2)=\langle a,t\mid tat^{-1}=a^2\rangle$).
\item[\textup{(b)}] Every $(4_1)_{2n,1}$, $n\ge1$, bounds a smooth proper disk of meridian index one in $X_P$. In particular the $(2,1)$-cable $(4_1)_{2,1}$ (breadth $2g=4$, $g=2$) bounds a smooth proper disk $D_{\mathrm{rat}}\subset X_P$; by Theorem~\ref{thm:rank-gradient}, every disk group for $(4_1)_{2,1}$ in any rational homology ball—including $\pi_1(X_P\setminus\nu(D_{\mathrm{rat}}))$—is nonamenable.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $P$ be the torus bundle over $S^1$ with monodromy $B$ as in (a), and let $W_0$ be the interval bundle of its orientation line. Since $\det B=-1$, the boundary is the orientation double cover, with monodromy $B^2=\bigl(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\bigr)$. This is the torus bundle obtained by capping the punctured-torus pages of $4_1$ in zero surgery, by the monodromy in Proposition~\ref{prop:fig8-class-three}. Choose the orientation of $W_0$ accordingly. Retraction to $P$ gives the indicated solvable group. Since $\det(B-I)=-1$ and $\Lambda^2 B=-1$, the Wang sequence gives
\[
 H_1(W_0;\Z)=\Z,\qquad H_2(W_0;\Z)=\Z/2,\qquad H_3(W_0;\Z)=0.
\]
The meridian of $4_1$ goes twice around the base of $P$. Attach a two-handle along it with the framing dual to zero surgery. The new boundary is $S^3$ with the belt circle $4_1$, and the cocore $D_0$ has exterior $W_0$ up to collars. For the resulting manifold $X_P$ the sole relative generator of $(X_P,W_0)$ is in degree two, with boundary twice a generator in degree one. Thus $H_1(X_P;\Z)=\Z/2$, the fiber class survives as $H_2(X_P;\Z)=\Z/2$, and $H_3(X_P;\Z)=0$. This gives the rational ball. For the separate example in $B^4$, use the ribbon disk of~\cite[Lemma~1(1),(3)]{FT} for the stevedore knot, where $\Z\ltimes\Z[1/2]\cong\mathrm{BS}(1,2)$.

In a product neighborhood $D^2\times D^2$ of $D_0$ take the braided disk $D_m$ parametrized by $z\mapsto(z^m,bz)$ for $0<b<1$. Its boundary is $(4_1)_{m,1}$ in the zero framing. In the relative homology of the product modulo $\partial D^2\times D^2$ it represents $m$ times the core by projection. Hence $[D_m]=m[D_0]=0$ in $H_2(X_P,\partial X_P;\Z)\cong\Z/2$ for even $m$. For $W_m=X_P\setminus\nu(D_m)$ the Thom generator in $H^2(X_P,W_m;\Z)$ maps to the dual of $[D_m]$, hence to zero. It therefore comes from $H^1(W_m;\Z)$, and the preimage evaluates to one on a meridian by restriction to a normal disk. This is precisely complexity one. Put $D_{\mathrm{rat}}=D_2$ and apply Theorem~\ref{thm:rank-gradient} with $g=2$.
\end{proof}

One can locate the failure of the mod-two argument even at index one. Write $W_{\mathrm{rat}}$ for the exterior of $D_2$. It is the union of $W_0$ and the braided-disk exterior in the product, along $D^2\times S^1$. The latter exterior has ordinary homology of a circle by excision. The overlap core maps to twice a generator in each piece, by the bundle covering on one side and linking on the other. Thus $H_1(W_{\mathrm{rat}};\Z)=\Z\oplus\Z/2$. In its primitive infinite cyclic cover the restriction to $W_0$ is primitive, and the overlap lifts to two contractible components. With $R=\Q[t^{\pm1}]$, Mayer--Vietoris therefore injects the homology of the lifted $W_0$ in degrees one and two. These groups are the homology of the torus with actions $B$ and $-1$ (orient the base so the meridian maps to $+2$) respectively. Moreover $H_1$ of the full cover surjects onto $R/(t+1)$ from the reduced degree-zero homology of the overlap. In particular the double cover fails to be a rational homology circle. The branch with characteristic polynomial $t^2-t-1$ has a nonzero exterior square of sign $-1$. For that choice the cyclotomic coefficient module $C$ contains a sign line. The sign class in degree two is a direct summand by the same Mayer--Vietoris sequence, so the second homology maps nontrivially to $C$. The universal coefficient sequence gives $H^2(W_{\mathrm{rat}};C)\ne0$. In fact $\lambda_{4_1}$ already bounds the framing disk on the $W_0$ side of the gluing, precluding extension with nonzero longitude.

\subsection{Limitations and open questions}\label{subsec:limitations}
We record four limitations of the present methods:
\begin{enumerate}
\item[\textup{(1)}] \emph{Higher multiplicities:} Theorem~\ref{thm:cables-main} gives no obstruction when every self-reciprocal irreducible factor of $\Delta_J$ has even multiplicity. Some such restriction is unavoidable: for any negative amphichiral knot $J_0$, the connected sum $J=J_0\# J_0=J_0\#(-J_0)$ is negative amphichiral with $\Delta_J=\Delta_{J_0}^2$ and is smoothly ribbon, so all of its cables $J_{m,\pm1}$ are smoothly slice.
\item[\textup{(2)}] \emph{Finite-dimensional characters away from $\theta=\tfrac12$:} Under the hypotheses of~\eqref{eq:unitary-twist-step}, each eigenphase $\theta$ contributes $2e\theta(1-\theta)$ to the jump. The polynomial $2\theta(1-\theta)$ integrates to $1/3$ on $[0,1]$, though $j\theta\in\Z$ is required here. Individual or phase-averaged vanishing at a single prime-power order away from $2$-powers is not established over arbitrary $\Z/2$-homology-ball exteriors without Alexander surjectivity. In particular, for $(8_3)_{2,1}$ the mod-$2$ argument of Section~\ref{sec:finite-proof} does not apply, whereas Section~\ref{sec:cables-proofs} does.
\item[\textup{(3)}] \emph{Higher-winding linear independence:} Theorem~\ref{thm:infinite-order} establishes infinite order and linear independence in $\Ctop$ only for winding $m=2$, where $g(t^2)\doteq p_+(t)p_-(t)$ gives two branches with $(-1)$-eigenspaces in their exterior squares. Extending topological linear independence to arbitrary even windings $m=2n\ge4$ for nonfibered negative amphichiral companions is beyond this argument.
\item[\textup{(4)}] The obstruction does not determine the full depth of $(4_1)_{2,\pm1}$ in the Cochran--Orr--Teichner solvable filtration~\cite{COT} or resolve the general slice--ribbon question.
\end{enumerate}

\subsection{Verification and reproducibility}\label{subsec:reproducibility}
The necessary calculations are given in the proofs. For example, in Proposition~\ref{prop:fig8-class-three}, multiplication of the displayed matrices gives $S(2S-3I)e_1=e_1+3e_2$. The obstruction vanishes at zero twist, where lifts need not be unique. The finite checks of selected matrices, groups and examples are supplementary and do not verify the topological steps.

No formal verification is claimed. In particular a formal proof would have to connect locally flat disk exteriors to the local-coefficient duality statements, construct the marked cobordisms and justify both signature defect formulas.

\raggedright
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}